\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=1.06in,right=1.06in,top=1in,bottom=1in,headheight=15pt,headsep=20pt]{geometry}
\usepackage[T1]{fontenc}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,newtxmath}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\definecolor{teal}{HTML}{2D507F}
\definecolor{ink}{HTML}{1B2D3D}
\definecolor{muted}{HTML}{4E6372}
\usepackage[linkcolor=teal,citecolor=teal,urlcolor=teal,colorlinks,bookmarksopen,pdftitle={How many waves of private voting preserve welfare?},pdfauthor={Joshua Nunley}]{hyperref}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-17pt}{7pt}{\normalfont\fontsize{17}{20}\selectfont\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-11pt}{4pt}{\normalfont\sffamily\fontsize{12}{15}\selectfont\bfseries\color{teal}}}
\makeatother
\renewcommand{\subsectionmark}[1]{}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\pr}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\dist}{\mathcal D}
\newcommand{\Gain}{\mathcal G}
\newcommand{\sig}{\tanh(\eps/2)}

\newcommand{\para}[1]{\par\smallskip\textbf{#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\fontsize{24}{27}\selectfont\bfseries How many waves of private voting\\[1pt]preserve welfare?\par}
\vspace{9pt}
{\large Joshua Nunley\par}
\end{center}
\begin{abstract}
A planner must choose one of $m$ alternatives. Each voter answers questions about a private ranking. We evaluate the winner by individual utilities consistent with the rankings, under worst-case preferences and prescribed play. With unit-sum utilities and fixed positive local privacy, two survey waves and one answer bit per voter suffice for distortion of order $\sqrt m$ at population $m\ln m$. Simultaneous replies require log population of order $(\ln m)^{3/2}$, even with arbitrary finite reply alphabets. We determine the leading distortion throughout that transition. For populations $m^{1+o(1)}$ above a sufficiently large multiple of $m\ln m$, attaining the full-ranking leading constant requires and admits a diverging number of waves. We allow returns to previous respondents in the lower bounds. We also determine the order for arbitrary known bounds on the ratio of unobserved individual utility totals. Their ratio changes both the population scale and the shape of the simultaneous transition.
\end{abstract}

\section{One decision from private answers}

Suppose a planner can send a second question after seeing the answers to a first one. How valuable is this opportunity if the planner can still use only one answer bit from each person? A first group of voters might identify names worth investigating. A second group can then be asked where those names appear together. For a single decision, it is unclear whether this division of labor has any value. The planner need only draw a lottery with good \emph{expected} welfare. A valuable alternative may be sufficiently well served by a very small chance of winning.

We find two different prices for deciding all questions in advance. The first is in population size. For example, with equal total stakes and fixed local privacy, even an electorate of size $m^{100}$ would eventually be insufficient for the full order of welfare. Two waves suffice with a population only logarithmically larger than the number of alternatives. The second price arises when the objective is the \emph{leading constant}. Even after overcoming the first obstacle, a planner near the two-wave population threshold must allow arbitrarily many waves to close the last constant gap.

\para{The experiment}
There are $m\ge2$ alternatives and $n\ge1$ voters. Each voter has a strict ranking and nonnegative utilities, weakly decreasing down it. A voter's sum of utilities lies in $[1,B]$. These totals are unobserved. The planner knows $B$ and may ask about rankings only. Equivalently, all totals are positive and their ratio is at most $B$, since a common scaling has no effect. The usual unit-sum model is $B=1$. All data are fixed before the coins. Requiring positive utilities strictly decreasing in the ranking gives the same worst-case ratios by mixing, at each fixed total, with strictly ordered positive values.

For a name $a$ write $U(a)$ for its average utility. The distortion of a rule with winner $W$ is the least $d$ such that
\[
                 d\,\E U(W)\ \ge\ \max_a U(a)
\]
on every such input. Voters follow the prescribed protocol. We impose no incentive, computational or public communication constraint.

In one wave the analyst publicly specifies each participant's question without access to any other reply in that wave. Replies within a wave are simultaneous. Given public randomness and the transcript of earlier waves, each respondent uses only their question, ranking, personal state and private randomness. In particular no respondent may use any other answer from the current wave. In later waves the analyst and respondents may use the whole earlier public transcript. Respondents have independent private coins, with memory across visits. There are no secret links. Questions, public randomness and the final draw are free. Replies are finite, with arbitrary alphabet. We allow any finite number of waves for unrestricted interaction, including one voter at a time.

Fix all public coins. For each possible transcript, take the probability of a given voter's sequence of replies on the indicated sequence of questions, integrating that person's private randomness. Replacing that person's entire ranking may multiply this probability by at most $\exp(\eps)$ in either direction, where $0\le\eps\le1$. This is a lifetime bound. It holds also for prefixes, by summing the full transcript inequalities with the other rankings fixed and cancelling their prefix factors. We can condition on a public coin outcome throughout and average afterwards. Common support follows from the two directions. The transcript likelihood for fixed rankings factors into one term per person and data-independent factors. The factors may be highly dependent as functions of a random transcript.

Let $\dist_w$ be infimal distortion with at most $w$ waves, and $\Gain_w=m/\dist_w$ the gain over the uniform guarantee. Write $\infty$ for unrestricted interaction. All logarithms are natural except where indicated. Put
\[
  M=\ln m,\qquad Y=n\eps^2,\qquad A=\eps\min\{n,\sqrt{n M}\},
  \qquad k=\sqrt{mB},\qquad R=m/k .
\]
Thus $k=BR$, and $R$ measures the possible gain at full order. Fix any $0<\delta\le1$ and assume $1\le B\le m^{1-\delta}$. Constants in these comparisons may depend on $\delta$ alone. Section~\ref{scale} removes this restriction, distinguishing the two logarithms that agree in order here.

\begin{thm}[All population sizes]\label{order}
Put $T_*=\min\{R,1+(A/B)/\ln(2+A/B)\}$. Then
\[
 \Gain_\infty\asymp\Gain_2\asymp T_* ,
 \qquad
 \Gain_1\asymp\min\left\{T_*,\frac R{\sqrt M}
                 \left(1+\frac{\ln(1+Y)}M\right)\right\}.
\]
Each achievable order uses at most one reply bit in total per voter.
\end{thm}

In particular distortion $O(k)$ is possible exactly for $Y=\Omega(k^2M)$ for two or more waves. In one wave the condition becomes $\ln(1+Y)=\Omega(M^{3/2})$. For $\eps=0$ every gain is exactly one by transcript independence and a least likely name as unanimous favorite. We use $\eps>0$ henceforth.

\para{A sharp version}
We use the scalar value from the full-ranking and joint-rank problems \cite{cost,joint}. For $L\ge0$ put
\begin{equation}\label{V}
 V(L)=\sup_{r,x}\left\{\sum_{j=1}^r \frac{x_j(1-X_j)}j+
                      L(1-X_r)^2\right\},
 \qquad X_j=\sum_{i\le j}x_i,\quad x_i\ge0,\quad X_r\le1.
\end{equation}
Lists are finite and may be empty. Set $C=V(0)$ and $\kappa=2\sqrt C$ ($1.0921056\ldots$ in \cite{cost}). Define
\[
 h=\frac{\ln k}M,\qquad
 I(h)=\frac14\int_0^{1-h}(h-u)^2\,du
       =\frac{h^3-(2h-1)^3}{12}.
\]

\begin{thm}[A simultaneous survey]\label{sharp}
As $m\to\infty$, whenever $t=(\ln Y)/M\to\infty$,
\[
               \dist_1=(1+o(1))\,2k\sqrt{V\left(M I(h)/t^2\right)}.
\]
One bit per voter achieves this equivalent. In particular $\dist_1/k\to\kappa$ if and only if $\ln(1+Y)/M^{3/2}\to\infty$.
\end{thm}

At $B=1$ the argument of $V$ tends to $1/(96c^2)$ when $\ln Y\sim c M^{3/2}$. At $B=m^{1/3}$ the scale changes to $k=m^{2/3}$ and the argument tends to $7/(324c^2)$. There are two opposing effects. The range of useful ranks gets shorter as stakes diverge. Within the remaining ranks, information on each preceding name gets more costly. At $t\to\infty$ with $t=o(\sqrt M)$ the equivalent simplifies to $2k\sqrt{M I(h)}/t$.

\begin{thm}[Depth near the interactive threshold]\label{depth}
There is a finite $a>0$ such that, for $Y\ge a k^2 M$ and $Y=k^{2+o(1)}$,
\[
                  \dist_w/k\longrightarrow\kappa
            \quad\Longleftrightarrow\quad w\longrightarrow\infty .
\]
The upper direction needs only $Y\ge a k^2M$ and one bit per voter. More precisely, for fixed $w\ge2$, $0<\theta<2^{1-w}$ and any fixed $a'>0$, there is a positive gap above $\kappa$ in $\dist_w/k$ along $a' k^2 M\le Y\le k^{2+\theta}$. The full-ranking benchmark in this population range is $(\kappa+o(1))k$.
\end{thm}

The constant $a$ is sufficient. A sufficiently small positive multiple of $k^2M$ fails even with unrestricted interaction, by the rare-name inequality below. Proposition~\ref{multiplier} bounds the critical multiplier explicitly, with a gap between necessity and sufficiency. Section~\ref{explicit} gives tests without unspecified constants for any finite population.

\para{Relation to earlier results}
Ordinal welfare distortion goes back to implicit utilitarian voting \cite{implicit}. The distinction between additive and multiplicative losses when stakes are large is important \cite{stakes}. Flanigan et al.\ \cite{reweight} study reweighting by individual stakes, including inexact information. Here the loss is multiplicative with only a bound on relative total stakes. The varying norm model of \cite{cost} normalizes each norm at a coordinate vector. Varying the scale of that vector, as here, is a separate restriction. At unit sums the full-ranking scalar, the prefix charges, a polynomial bound, the list optimizer, and the one-degree moment construction used below are from \cite{cost,joint}. In particular, exact joint rank tables of growing order $d$ give a transition governed by $V(M/(8d^2))$ in \cite{joint}. A private reply may test a property of the entire permutation. An order-$d$ table does not specify its law. Conversely the rule receives noisy replies in place of exact tables. The rank-dependent degrees and simultaneous cancellation for several degrees will matter.

Mohsin et al.\ \cite{private} consider privacy of a voting outcome with positional welfare. A trusted authority with raw rankings may protect the winner's release without protecting the incoming replies. Hillebrand et al.\ \cite{margins} consider both models and ask when the winner of a specified rule can be recovered. We optimize the rule for welfare, without a margin assumption. Our lower bounds apply to collection under local privacy. They need not apply to such an authority.

Private frequency estimates and one-bit reporting are established tools \cite{freq,heavy}. Separations by interaction and number of rounds are known, including masked parity \cite{learn} and pointer chasing \cite{rounds}. Moment methods also give noninteractive learning lower bounds \cite{df}. Here the hard step is passing from information to the \emph{one name elected}, sometimes with vanishing election probability. The low-population construction increases that probability without needing to identify the name reliably. At the leading constant a different obstruction appears. A fixed sequence of pair interactions forces correlation with a last hidden sign specifically at the winner.

\para{Proof plan}
Section~\ref{size} proves the unrestricted order and gives two-wave and inexpensive simultaneous surveys. Sections~\ref{scalar}--\ref{hidden} determine the cost of a simultaneous survey. Section~\ref{pilot} reaches the full leading coefficient with a growing number of waves. Sections~\ref{history}--\ref{chain} prove the fixed-depth gap.

\section{Population size and two waves}\label{size}

\subsection{A rare name under interaction}

Suppose a rule guarantees welfare fraction $T/m$, where $T$ exceeds a large constant. On a fixed unanimous ranking some name $a$ wins with probability at most $1/m$. Independently switch each row with probability $p=4/(BT)$ to a ranking putting $a$ first. Pay $B$ to $a$ on switched rows and one unit uniformly elsewhere. All random input constructions below average inequalities required on every fixed input.

Let $K$ be the switch count and $P_a$ the winning probability on the realized rankings. Since the benchmark earns at least $BK/n$,
\[
       (T/m) Bnp\le B\E[K P_a]+n/m,\qquad
       \E[K P_a]\le np\exp(\eps)\E P_a .
\]
The second bound forces one row to switch, comparing with its mixed law by lifetime privacy. Thus $\E P_a\ge3T/(4\exp(\eps)m)$, even if switching any row is very unlikely.

Relative to the original transcript law, the new density is $L_p=\prod_i(1+p Z_i)$, where $1+Z_i$ is voter $i$'s reply likelihood ratio on the given path. Hence $|Z_i|\le2\eps$. The bound $L_p\le\exp(2np\eps)$ gives $BT\ln T\lesssim n\eps$. Also $\E_0 L_v=1$ for \emph{all real} $v$. This follows for $0\le v\le1$ by normalization and everywhere by polynomial identity. Equivalently extend one coordinate at a time by affinity.

For $q\ge1$ with $2qp\eps\le1/2$ the factors of $L_{qp}$ are positive. Comparing $q\ln(1+pZ_i)\le qpZ_i$ with $\ln(1+qpZ_i)$ gives
\[
       \E_0 L_p^q\le\exp(O(n q^2p^2\eps^2))\E_0 L_{qp}.
\]
H\"older on the event of electing $a$ gives $\ln T\le O(1)+M/q+O(nqp^2\eps^2)$. For $n\ge M$ take $q=\sqrt{M/n}/(4p\eps)$. If this is less than one then $BT\le16\eps\sqrt{n/M}$ and $\ln T\le M$ suffice. In all cases for large $T$,
\begin{equation}\label{rare}
                         BT\ln T\lesssim A.
\end{equation}
Consequently $T=O(1+(A/B)/\ln(2+A/B))$. For $n<k$ the pointwise bound gives $T=O(R)$ as well. Otherwise use $\lfloor k\rfloor$ nearly equal groups each with a different favorite. Pick the least likely such favorite. Give its supporters $B$ concentrated on it and everyone else one unit uniformly. The benchmark earns $\gtrsim B/k$ and the lottery $O(B/k^2+1/m)=O(1/m)$, proving $T=O(R)$.

\subsection{Buying coverage}

For a nonnegative measure $y$ on names its welfare is $\sum_a y_a U(a)$. On row $i$ let $P_i(a)$ be the prefix through and \emph{including} $a$. Every member earns at least that voter's utility for $a$. At rank $j$ the uncovered utility is therefore at most
\begin{equation}\label{charge}
                      B\,\pos{1-y(P_i(a))}/j .
\end{equation}
An average shortfall at most $b$ for each benchmark can be met by adding $b$ per name since every row has total at least one. On the other hand adding $1/J$ per name covers all benchmarks beyond rank $J$ on those rows by prefix mass alone. This distinction matters for large $B$. For a fractional goal $d$ replace one by $d$ in \eqref{charge}. We may use different purchases on disjoint sets of rows for each benchmark. The same reasoning applies to expected measures by linearity.

For an incidence question on at most $r$ names fill unused slots with distinct dummies. Use public independent fair signs $Z_a$ on all names and dummies, independently for each voter. Return a sign $U$ of conditional mean $\rho=\sig$ times the sign of the sum on the set, breaking ties by a private fair coin. Privacy holds at each public draw since $(1+\rho)/(1-\rho)=\exp(\eps)$. By symmetry the decoded sign $D_a=U Z_a$ satisfies
\[
 \E D_a=\gamma_r\one_{\{a\text{ present}\}},\qquad
 \gamma_r=\rho\,\E|Z_1+\cdots+Z_r|/r\asymp\eps/\sqrt r.
\]
The order follows from the second and fourth moments of the sum. For distinct real names $\E D_aD_b=0$ since $U^2=1$. Assign each voter independently to at most one question across all waves. Expose fresh signs only in the wave using them.

For this section shrink $T_*$ by a sufficiently small constant depending only on $\delta$, rounding down to $T$. Bounded desired gains are covered by uniform choice. We may take $T$ large, $T\le R$, with $BT\ln(2T)$ at most an arbitrarily small fixed multiple of $A$. Seek fraction $d=T/m$ before normalizing a constant total mass. Use bands $r,\ldots,2r-1$ with dyadic $r\le T$. Later ranks are covered to level $d$ by one unit of uniform mass. In each band we can leave unpaid, for each name, occurrences on up to a fraction
\[
                          u_r=r^{7/8}/(BT)
\]
of all rows. The total cost of compensating uniformly is at most $mdB\sum_r u_r/r=\sum_r r^{-1/8}=O(1)$. For variable costs impose deterministic mass and list caps. Check before any further adaptive question, falling back to uniform on overflow. Fill unused mass uniformly. For analysis one may draw unused coins fictitiously.

\subsection{Small gains without reliable identification}

Suppose $T\le R^{2/5}$. Assign each voter to band $r$ with probability $\pi_r=c_0r^{-1/8}$ for a sufficiently small fixed $c_0>0$ and ask its incidence question. Define
\[
 l=n\pi_r u_r/2,\qquad D=T r^{1/8},\qquad K_0=R^{2/3},
       \qquad (1+\lambda\gamma_r)^l=D.
\]
For each name $b$ use $W_b=\min\{K_0,\prod_{i\ {\rm assigned}}(1+\lambda D_{ib})\}$. Give the lottery proportional to these weights mass $r^{-1/8}$. Our choices ensure
\[
 \lambda\lesssim\frac{BT\ln(2T)}{n\eps\,r^{1/4}}\le1/2,\qquad
                 2n\pi_r\lambda^2\le\ln(R^2)/40.
\]
Indeed $l\gamma_r\gtrsim n\eps r^{1/4}/(BT)$ and $\ln R\ge\delta M/2$. Thus $\ln D/l$ is small and exponentiation gives the first bound. The second uses $A^2\le n\eps^2 M$ and the initial shrinkage.

Fix a name $a$ of band frequency at least $u_r$. By binomial concentration with probability bounded below the group has at most $2n\pi_r$ rows and at least $l$ occurrences of $a$. Only the analysis uses this event. Condition on such an assignment.

\begin{enumerate}
\item At $\lceil l\rceil$ occurrences the uncapped product has mean in $[D,2D]$ and second moment at most $4D^2\exp(2n\pi_r\lambda^2)$. For sign mean $\mu\ge0$ use $1+2\lambda\mu+\lambda^2\le(1+\lambda\mu)^2\exp(\lambda^2)$. Clipping loses at most the second moment divided by $K_0$, which is $o(D)$ since $D\le R^{9/20}$. More occurrences increase the product stochastically. Thus $\E W_a\ge D/2$.
\item At most $4BD$ names have more than $l$ occurrences. Their weights total at most $4BDK_0=o(m)$. At $j\le l$ occurrences the mean is at most $D^{j/l}\le1+jD/l$ by convexity. These terms total at most $m+4BD^2=O(m)$ since $m=BR^2$.
\item Distinct decoded signs have nonpositive covariance. For binary signs this makes the conditional mean of one decreasing in the other. Hence conditional on $a$'s sign vector, the conditional expectation of $W_b$ decreases coordinatewise for $b\ne a$, whereas $W_a$ increases. Successive conditioning on independent row coordinates gives $\E W_a W_b\le\E W_a\,\E W_b$ (in one coordinate expand the covariance). Cauchy--Schwarz now yields
\[
 \E\frac{W_a}{\sum_b W_b}\ge
 \frac{(\E W_a)^2}{\E[W_a\sum_b W_b]}
 \ge\frac{\E W_a}{K_0+\sum_b\E W_b}\gtrsim D/m .
\]
\end{enumerate}
Removing the conditioning and weighting the band gives expected mass at least a constant times $d$ for $a$. Multiply the purchases by a fixed constant and compensate uncovered occurrences as above.

\subsection{Two waves for larger gains}\label{large}

For $T>R^{2/5}$ we have $\ln T\gtrsim_\delta M$, hence $Y\ge C_2 B^2 T^2 M$ for a sufficiently large constant $C_2$. Give each wave-band pair assignment probability $\pi_r$ as above, reducing $c_0$ if needed. In wave one estimate the band frequency $p_b$ by the sum of assigned decoded signs divided by $n\pi_r\gamma_r$. With probability $1-o(1)$ all errors are at most $u_r/16$. Hoeffding's exponent is at least a constant times $Y\pi_r^2 u_r^2/r\gtrsim C_2 r^{1/2}M$.

For this band write
\[
 \mathcal P=\{b:\widehat p_b\ge u_r/4\},\quad
 \mathcal H=\{b:p_b\ge u_r/2\},\quad
 \mathcal L=\{b:\widehat p_b\ge3u_r/4\}.
\]
On success $\mathcal L\subseteq\mathcal H\subseteq\mathcal P$ and $\mathcal L$ contains every name of frequency at least $u_r$. Only the outer sets are computed. Give each name in $\mathcal P$ mass $d/l$, $l=\lceil\sqrt r\rceil$. This costs $O(dr/(l u_r))=O(r^{-3/8})$ since $BT^2\le m$. It covers every occurrence having at least $l$ such names through it in the band.

In wave two ask for incidence among the first $l$ names of $\mathcal L$ in that band, with the same estimator using $\gamma_l$. Pay $d$ to every name estimated at least $u_r/2$. For a benchmark of frequency at least $u_r$, every occurrence unpaid in the first step has fewer than $l$ members of the \emph{fixed} set $\mathcal H$ through it. Every such occurrence would be included in the new query. If this deterministic set of occurrences has frequency at least $u_r$, its wave-two assigned count is at least $3n\pi_r u_r/4$ with high probability. This concentration is taken before conditioning on first replies. Otherwise the unpaid frequency is small enough to discard.

Conditional on assignments and first replies, the fresh signs give errors at most $u_r/8$ about the assigned counts divided by $n\pi_r$, simultaneously with high probability, by the same Hoeffding bound. Group sizes are at most $2n\pi_r$ with high probability. Thus the second purchase covers the required names and costs $O(dl/u_r)=O(r^{-3/8})$ by counting incidences. The estimates union bound over $O(m\ln m)$ tests. Nonnegative welfare on failure gives the asserted order.

\subsection{A simultaneous fallback}

For $T_1\le T$ also bounded by $R/\sqrt M$, the small-gain construction suffices if $T_1\le R^{2/5}$. Otherwise estimate the mean reciprocal rank of each name. Select one dyadic band from the entire ballot with probability $\pi_r$ proportional to $r^{-1/2}$. Independently keep each name at position $j$ in it with probability $r/j$, fill to $r$ with dummies and ask the incidence question. Divide the decoded sign by $\pi_r r\gamma_r$ for the selected band. The result is bounded by $O(1/\eps)$ and has mean $1/j$ for a name at rank $j$. One can truncate to any initial segment by never retaining later names.

Since $Y\ge C_2 B^2 T_1^2 M$, the estimates have simultaneous errors at most $1/(8BT_1)$ with high probability. Pay $T_1/m$ to all names estimated above $1/(2BT_1)$. There are $O(BT_1 M)$ on success by the harmonic sum, costing $O(1)$ in total. Each missed name has welfare at most $1/T_1$, covered at the required fraction by uniform mass one. This gives the simultaneous achievable order for bounded $\ln(1+Y)/M$. Larger ratios require a different survey.

\section{A common price for early positions}\label{scalar}

We give the scalar and iteration details needed from \cite{joint,cost}. For a list starting at position $j$ with mass $b$ left, the sum of ordinary terms from then on is at most $b^2/(2j)$, since $x(b-x)\le(b^2-(b-x)^2)/2$. Thus $V(L)=L$ for $L\ge1/2$. For $L>0$ an optimizer can be taken finite by cutting off just before $j$ with $1/(2j)\le L$. Indeed any tail including the terminal payment is bounded by $Lb^2$. Also $V$ is nondecreasing and 1-Lipschitz.

Write $C_r$ for the best value on $r$ positions with terminal coefficient zero. Then $C_r\uparrow C$. If the continuation optimum at $j+1$ is $c$ per squared unit of mass, at $j$ maximize
\[
                  x(b-x)/j + c(b-x)^2,\qquad 0\le x\le b.
\]
For $c<1/(2j)$ the chosen fraction of mass left is $1/(2(1-jc))$. Otherwise it is one. Every finite optimizer leaves positive mass. In particular $V(L)>C$ for $L>0$. To see this choose $r$ with $1/(2(r+1))<L$. The best $r$-term value with that smaller terminal coefficient dominates $C$, and increasing it to $L$ strictly improves the value at its optimizer.

For $C_r$, every choice has positive mass since the continuation coefficient is at most $1/(2(j+1))$. For each fixed prefix the masses stay bounded below as $r$ increases. The first derivatives at this interior optimum give
\begin{equation}\label{group}
 D_i=\sum_{j=i}^r x_j/j=(1-X_i)/i,\qquad
 D_1=2C_r,\qquad \sum_i x_iD_i=C_r.
\end{equation}
For the second identity, scale all $x_i$ together. The linear part is twice the quadratic part by stationarity. For a positive terminal price $H/4$ we instead maximize jointly over $x$ and $y\ge0$ the expression
\[
            \sum_i x_i(1-X_i)/i + Hy(1-X_r-y).
\]
At the optimum $y=(1-X_r)/2>0$. With $D_i'=D_i+yH$ using the tail sum definition of $D_i$, the same scaling gives
\begin{equation}\label{mix}
 \sum_i x_i/i+yH=2V(H/4),\qquad
 \sum_i x_i D_i'+y^2H=V(H/4).
\end{equation}
Zero entries cause no problem when scaling. For $H\ge2$ one may take $r=0$ and $y=1/2$.

\subsection{A trial measure}

Write $y$ now for a measure of total mass $\lambda$ and $a_j$ for the $j$th name on a particular row. Put $x_j=\min\{y_{a_j},(1-\sum_{i<j}y_{a_i})_+\}$. Then
\begin{equation}\label{trial}
 \sum_{j\le r} y_{a_j}\frac{\pos{1-\sum_{i\le j} y_{a_i}}}j
                  =\sum_{j\le r}x_j(1-X_j)/j .
\end{equation}
The summands agree even if the prefix first reaches one at $j$, since both vanish. Call the coefficient multiplying $y_{a_j}$ its charge. A modified nonnegative charge dominating it is also sufficient for coverage.

For example, with complete ballots the weighted sum of mean charges is at most $C$ at every $y$. The following elementary iteration turns such an average into a simultaneous bound. Suppose at each step the computed vector $g\in[0,2]^m$ dominates the mean charges used, with additive excess at most $2/m$. Let $V_*$ bound the true $y$-weighted sum. Start with the uniform probability $q$. At each of $m^3$ steps put $y=\lambda q$, compute $g$, multiply each weight by $1+g_a/m$ and renormalize. The log normalizer is at most $q\cdot g/m$, and the log of each multiplier is at least $g_a/m-2/m^2$. Comparing initial and final probabilities gives
\begin{equation}\label{iterate}
         \max_a \overline{g_a}\le V_*/\lambda+O(1/m)
\end{equation}
where the bar averages all steps. By \eqref{charge}, adding $B\max_a\overline{g_a}$ to each name in $\bar y$ pays all processed ranks. The measure can then be normalized. Using all ranks, exact charges and $\lambda=k\sqrt C$ gives full-information distortion at most $\kappa k+O(B)$, with $B=o(k)$.

\subsection{The unrestricted lower benchmark}

Suppose $n\gg k M$, which includes the regimes in Theorems~\ref{sharp} and~\ref{depth}. Fix $r$ and take the optimizer in \eqref{group}. Set $\lambda=k/\sqrt{C_r}$. For each $i\le r$ use a disjoint group of $N_i=\lceil\lambda D_i\rceil$ names. Each ballot independently chooses a uniform member of each group for its position $i$, then ranks the $m-O_r(k)$ ordinary names, then all remaining members. A long payment means one unit spread equally through the end of the ordinary names.

For each member of group $i$ use a test of weight $x_i$. When that member is shown pay $B$ uniformly on the first $i$ positions, otherwise pay long. Its benchmark is the named member. The sum of the weighted benchmark utilities is at least $B\sum_i x_i/i=2BC_r$ on every profile. On each row the total long-test weight is at most $\sum_i N_i x_i=\lambda C_r+O_r(1)$. Each ordinary name thus receives at most $(1+o(1))B/\lambda$ on average. Each group name receives short utilities only on rows where shown, at most $BD_i$ then, and long utilities only then as well. With probability tending to one all show frequencies are $(1+o(1))/N_i$ by Chernoff and $n/k\gg M$. Fix such a profile. Every group name earns at most $(1+o(1))B/\lambda$ in aggregate. All tests use the same lottery since replies see only rankings. This proves a lower bound $(2\sqrt{C_r}-o(1))k$. Send $r\to\infty$.

\section{Pricing a simultaneous survey}\label{survey}

We prove the upper bound of Theorem~\ref{sharp}. First suppose $t\to\infty$ and $t=O(\sqrt M)$. Fix small $\eta,\tau>0$. Use
\[
 J=\lceil R M\rceil,\, r=\lfloor\sqrt t\rfloor,\,
 w_j=\max\{\tau,h-(\ln j)/M\},\,
 D_j=\lfloor(1-\eta)t/w_j\rfloor,\,
 s_j=\min\{D_j,\lfloor\sqrt{1+3j/4}\rfloor\}.
\]
Only $r<j\le J$ needs these degrees. A position of order $m^u$ will cost roughly $(h-u)\ln m$ in log population per additional interaction. Thus the allowed degree rises down a ballot.

\subsection{One row}

Use the trial of Section~\ref{scalar} with $\lambda$ specified below and exact charges through rank $r$. Increase the remaining fraction to
\[
          b=\max\{M^{-1},1-\sum_{i\le r}y_{a_i}\},
          \qquad z_a=\min(y_a/b,1),\qquad f_a=4z_a(1-z_a).
\]
At position $j$ after $r$ through $J$, put $S_j=\sum_{r<i<j} f_{a_i}$ and charge
\begin{equation}\label{poly}
      \frac{b(1-z_{a_j})}j P_{s_j}(S_j/j),\qquad
      P_s(\sin^2 v)=\frac{\sin^2(sv)}{s^2\sin^2 v}.
\end{equation}
At zero use the limit. Charge zero beyond $J$ and separately add $1/J$ per name. This kernel from \cite{joint} is a polynomial of degree $s-1$. Indeed it is the squared modulus of the average of $\exp(2i l v)$ for $0\le l<s$, with $i$ the imaginary unit. For $p\in[0,1]$ it satisfies
\[
 0\le P_s(p)\le1,\qquad p P_s(p)\le 1/s^2,\qquad
                     P_s(p)\ge 1-(s^2-1)p/3.
\]
For the last bound write the squared modulus as an average of cosines of differences and use $|\sin(dv)|\le |d\sin v|$ for integer $d$. The average squared difference of the indices is $(s^2-1)/6$. The absolute coefficient sum is at most $10^{s+1}$ by the cosine recurrence with $\cos(2v)=1-2p$.

Since $f_a\le4z_a$ and $s_j^2-1\le3j/4$, the kernel is at least the positive part of $1-\sum_{r<i<j}z_{a_i}$. Multiplying by $1-z_{a_j}$ still covers the positive part after including $j$. With the increased residual, \eqref{poly} thus dominates the original charge.

\para{The weighted sum}
Multiplication by $y_{a_j}$ gives precisely $(b^2/4)f_{a_j}P_{s_j}(S_j/j)/j$, including when $z_{a_j}=1$. Temporarily omit $b^2/4$. Terms with $S_j<1$ sum to at most $2/(r+1)$ since each increase of $S$ is at most one. For $S_j\ge1$ the term is at most $f_{a_j}/(s_j^2 S_j)$. The sum of $f_{a_j}/S_j$ on such positions up to $v$ is at most $\ln v+1$, by telescoping $\ln S-1/S$ (its increase over $[S,S+f]$ is at least $f/S$ for $0\le f\le1$). If $s_j<D_j$, then $j=O_\tau(t^2)$ and $s_j^2\gtrsim r$. Such terms cost $O_\tau(\ln(2t)/r)=o(1)$.

For the rest, Abel summation with decreasing $D_j^{-2}$ gives an upper bound
\[
 \frac{\ln(r+1)+1}{D_{r+1}^2}
 +\sum_{j=r+2}^{J}\frac{\ln j-\ln(j-1)}{D_j^2}
 \le o(1)+(1+O_\tau(1/t))\frac{M}{(1-\eta)^2t^2}
          \int_0^{(\ln J)/M}\max\{\tau,h-u\}^2\,du .
\]
The first term is $o(1)$ and the sum uses right endpoints of a decreasing function. Replacing the integration endpoint by $1-h$ changes the integral by $o(1)$. Put
\[
           L=\frac{M}{4(1-\eta)^2 t^2}
                       \int_0^{1-h}\max\{\tau,h-u\}^2\,du .
\]
Together with \eqref{trial} the total weighted charge is at most $V(L)+o(1+L)$ on each row. Indeed the increase in the squared positive residual is at most $M^{-2}$. Use $\lambda=k\sqrt{V(L)}=O(k\sqrt M)$.

\subsection{Estimating the charges before knowing the trial}

The answers must serve every step of the iteration even though no voter sees an iterate. Each voter selects a public question type independently and uniformly. Include all ordered head indicators. For the other types specify the ordered head, position $j$, name at $j$, and a power $0\le d<s_j$. The type count $N$ satisfies $\ln N=O_\tau((r+1)M)=o(\ln Y)$. We will estimate each power of $S_j/j$ multiplied by the indicator of the specified match. Exact head indicators are handled as degree zero. A mismatch produces a private fair sign.

Let $v$ be the incidence vector of positions strictly between $r$ and $j$, and use $f$ computed by the analyst at the \emph{specified} head. Put $a=\sqrt j$, $b_0=\sqrt{4\lambda M}$. Then $\|v\|_2\le a$ and $\|f\|_2^2\le\sum f_i\le4\lambda/b\le b_0^2$. For the selected type use $d$ independent public arrays $Z_l$ of independent fair signs on all names. Write $[x]$ for truncation to $[-M^2,M^2]$ and set
\[
             U_l=[\langle Z_l,v\rangle/a],\qquad
             V_l=[\langle Z_l,f\rangle/b_0].
\]
On a match the voter sends a sign $X$ of conditional mean $\rho\prod_l(U_l/M^2)$. This depends on the actual ballot and public question alone, satisfies privacy, and uses only a prefix. For that type evaluate the following statistic, zero on all other types,
\begin{equation}\label{estimate}
            \frac{N X}{\rho}
                \left(\frac{a b_0 M^2}{j}\right)^d\prod_l V_l .
\end{equation}
Compare its expectation with the expression after removing both truncations in the product of first moments. For each array the untruncated mean product is $\langle v,f\rangle/(a b_0)$. The difference is $\exp(-\Omega(M^4))$ by the sign-sum tail at unit scale and bounded fourth moments. Independence over $l$, the degree bound $O_\tau(\sqrt M)$ and the factor $(a b_0/j)^d=\exp(O_\tau(M^{3/2}))$ preserve this error order. The expectation therefore gives the requested quantity up to this negligible bias. This use of products avoids a sign for every ordered tuple.

The squared range of \eqref{estimate} times $\eps^2$ is at most a constant times $N^2(4\lambda M^9/j)^d$. Its logarithm is at most
\[
             o(\ln Y)+d(w_j M+O(\ln M))
                       \le (1-\eta/2)\ln Y .
\]
Round each computed mean charge in the iteration to a multiple of $1/m$. Even counting every possible history of grid vectors in $[0,2]^m$ for $m^3$ steps gives only $\exp(O(m^4\ln m))$ possible trial measures. For each fixed measure the responses on the fixed profile are independent across rows. Hoeffding and a union bound therefore give errors at most $Y^{-\eta/10}$ simultaneously over all types and measures with probability $1-o(1)$, since $Y^{3\eta/10}$ dominates every polynomial in $m$.

Summing over types with kernel coefficients costs at most $N\,10^{1+\max s_j}=\exp(o(\ln Y))$. Hence every mean charge is known within $m^{-2}$ on that event. Clip to $[0,1]$, add $m^{-2}$ and round upward to the grid. These charges dominate the true ones with excess at most $2/m$. The iteration \eqref{iterate} and the late uniform purchase give total mass at most
\[
              \lambda+\frac{k^2}{\lambda}\big(V(L)+o(1+L)\big)
                           +O(B)+m/J
                 =(2+o(1)) k\sqrt{V(L)} .
\]
Only on success is this bound needed. The output is normalized on every history, and failure cannot give negative welfare. Let $\eta,\tau\downarrow0$. Since $I(h)$ stays bounded away from zero for fixed $\delta$, the Lipschitz bound and $V(L)\ge\max(C,L)$ give the asserted relative upper error.

If $t/\sqrt M\to\infty$, use an effective design value $t'=c\sqrt M$ with $c$ an arbitrary fixed large constant. The full population only improves concentration. Then let $c\to\infty$. Subsequences suffice for the general assertion.

\section{Indistinguishable elections across rank scales}\label{hidden}

To reverse the survey bound we first need a simultaneous obstruction against \emph{all} bounded tests of a ballot. We construct different elections singling out different hidden names. Most visible names must be unhelpful on the very rows that give the target high utility. We accomplish both objectives by coupling several bands to one latent angle per ballot.

\subsection{Angular identities}

Take a positive integer $D$ and nodes $\theta_l=l\pi/D$, $0\le l\le D$, with weights $\omega_0=\omega_D=1/2$ and $\omega_l=1$ otherwise. Write $p_a(\theta)=\sin^2(a\theta/2)$ for integer costs $1\le a\le D$. Define a measure $\pi_*$ on odd nodes and measures $\nu_a$ on even nodes by
\[
 \pi_*(\theta_l)=\frac{2\omega_l}{D^2p_1(\theta_l)}\quad(l\ {\rm odd}),
 \qquad
 \nu_a(\theta_l)=\frac{2\omega_l}{D^2}
                      \frac{p_a(\theta_l)}{p_1(\theta_l)}
                       \quad(l\ {\rm even}).
\]
Use $a^2$ for the ratio at zero. Then $\pi_*$ is a probability measure and
\begin{equation}\label{angle}
 \nu_a(\{0\})=\frac{a^2}{D^2},\qquad \nu_a([0,\pi])=\frac aD,\qquad
 \int f\,d\nu_a=\int f p_a\,d\pi_*
                  \quad(\deg_{\cos}f\le D-a).
\end{equation}
Indeed, summing roots of unity and folding about $\pi$, the even and odd sums with weights $2\omega_l/D^2$ each integrate the constant coefficient divided by $D$ on cosine polynomials of degree below $D$. The ratio $p_a/p_1$ is the squared modulus of a length-$a$ geometric sum, of cosine degree $a-1$ and constant coefficient $a$. This gives \eqref{angle}, and $a=D$ on odd nodes proves normalization. For $a=1$ this is the two-measure construction of \cite{joint}. We need the same odd-node law for all the costs.

\subsection{A common reference experiment}

Use finitely many disjoint bands of $b_i$ consecutive slots, each with integer cost $a_i$. For band $i$ take $q_i\ge b_i$ disjoint public blocks of $s$ names each. Hide in each block one uniformly chosen member, independently, once for the entire election. Call the vector of hidden members $A_0$. On each row, independently deal $b_i$ distinct blocks to the slots in order, uniformly without replacement and independently across bands. A success at a slot displays its block's hidden member. A failure displays a fresh independent uniform member of the same block, possibly that very member. A separate head before these bands is allowed, using disjoint names sampled independently of the hidden vector, angle, deal and band displays. Complete each ballot using only the head, the deal, the displayed names and independent randomness. In particular the head and completion provide no side information about the angle or hidden vector beyond those inputs.

Let $\mathcal K$ be the set of distinct costs, $\mu=\sum_{a\in\mathcal K}\nu_a$, $0<\xi<1$ and $\sigma=(1+\mu([0,\pi])/\xi)^{-1}$. Independently on each row, draw an angle from $\sigma(\pi_*+\mu/\xi)$. Under the reference, given the angle and deal use independent successes of probability $(1-\xi)p_a$ at each cost-$a$ slot, on \emph{both} parities. For a test of one block in band $i$, if that block is dealt, change only its success probability. On odd nodes replace it by zero. On even nodes add
\[
                (1-\xi)\xi\,\frac{d\nu_{a_i}}{d\mu} .
\]
This stays in $[0,1]$ and the signed change times the angle law is $\sigma(1-\xi)(\nu_{a_i}-p_{a_i}\pi_*)$. Mark a target success on the zero angle. At any specified slot in that band the mark probability is $\alpha_i/q_i$, where
\begin{equation}\label{mark}
                    \alpha_i=\sigma(1-\xi)a_i^2/D^2 .
\end{equation}
On such a mark every other slot in every band displays a fresh uniform name in its dealt block. The angle must be common. Independent angles could leave valuable hidden names in earlier bands on a marked row.

\subsection{A projection estimate}

For a subset $S$ of blocks let $S_i$ be its portion in band $i$, with total cost $c(S)=\sum_i a_i |S_i|$. Suppose that
\begin{equation}\label{deal}
       \prod_i(b_i/q_i)^{|S_i|}\le p_*
                       \quad\hbox{whenever } c(S)>D .
\end{equation}
For any function of a whole ballot bounded in modulus by one, let $g_d(A_0)$ be the difference between test and reference expectations conditional on deal $d$ and the hidden vector. Then
\begin{equation}\label{energy}
                  \E_{A_0}|\E_d g_d(A_0)|^2\le4p_* .
\end{equation}

To see this, for each independent hidden coordinate decompose the identity as the averaging projection plus its complementary centering projection. Expand the product. The component indexed by $S$ centers exactly those coordinates and averages the rest. Distinct components are orthogonal, including between functions for different deals, by averaging a coordinate on which they disagree.

Only subsets of dealt blocks can occur. Moreover the component vanishes whenever $c(S)\le D$. Indeed average first outside $S$. If the target is averaged, changing its coin cannot matter. Otherwise its signed change multiplies the difference between displaying the target and displaying a uniform choice. All other averaged coordinates display independent uniform choices, while each unaveraged slot of cost $a$ contributes cosine degree at most $a$. The remaining degree is at most $D-a_i$, so \eqref{angle} cancels the difference before the centering projections.

For a surviving component, the probability of being dealt is at most the left side of \eqref{deal}, by sampling without replacement. Pointwise Cauchy--Schwarz thus bounds the square of its deal average by $p_*$ times its deal-averaged square. Sum by orthogonality. Since $|g_d|\le2$, this proves \eqref{energy}. In particular the argument pays no factor for the number of possible subsets.

Fix the public coins of any one-wave survey. For a given reply use its density relative to a fixed ranking, subtract one and divide by $2\eps$. This is a bounded test of modulus at most one. The density of the reference experiment is at least $\exp(-\eps)$ relative to the fixed ranking. Integrating \eqref{energy} against that ranking's reply law gives expected one-row chi-squared divergence from the reference at most $O(\eps^2 p_*)$, averaging over the hidden vector. Conditional on this vector the reply laws are products across voters. Add relative entropies, use their chi-squared upper bounds, then Pinsker and Jensen. The expected total variation of winner laws between any specified test and the reference, averaging over the hidden vector, is at most
\begin{equation}\label{tv}
                              O(\sqrt{Yp_*}).
\end{equation}
The final random choice and the averaging over public coins cannot increase this bound.

\subsection{An order bound without empirical concentration}

Take one band at the start with cost one, $\xi=1/2$,
\[
    D=\lceil30(1+\ln(1+Y)/M)\rceil,\quad
    b=\lfloor R^{1/4}\rfloor,\qquad s=\lceil R^{1/2}\rceil .
\]
With $\alpha$ from \eqref{mark}, set
\begin{equation}\label{correct}
            H=\alpha\sum_{j=1}^b1/j\asymp_\delta M/D^2,\qquad
                         q=\lceil\sqrt{mBH}\rceil .
\end{equation}
When $H<1$ the required upper bound on gain already follows from $\Gain_1=O(R)$. Otherwise $qs=o(m)$, $b/q\le m^{-1/3}$ for large $m$, and \eqref{tv} with $p_*=m^{-D/3}$ is $o(m^{-3})$.

Choose a target block uniformly and use its test. On a mark in slot $j$ pay $B$ uniformly through $j$, and otherwise one unit over the whole ballot. Conditional on the target and hidden vector, its designated name earns between $BH/q$ and $BH/q+1/m$ in mean utility. Any other name receives at most $1/m$ plus
\[
               O\left(\frac{B\alpha b}{q^2s}\right)=o(1/m).
\]
Indeed at a mark in slot $j$ a preceding appearance of a specified other name has probability at most $(j-1)/((q-1)s)$, and a decoy of the target block cannot appear earlier.

The election may depend on a particular realized high-value row. Replace just that row by an independent copy for computing the winner, keeping its original utility for payment. By lifetime privacy the original expected payment is at most $\exp(\eps)$ times the new one. Conditional on the target and hidden vector the new winner has its original marginal law and is independent of the paid row. This works for every $n$. By \eqref{tv}, the average probability of the designated name is at most $1/q+o(m^{-3})$, since the reference lottery is common to all $q$ targets for the same hidden vector. The winner therefore earns in expectation
\[
           O\big(1/m+BH/q^2\big)=O(1/m)
\]
against benchmark at least $BH/q$. This is why the factor $H$ multiplies $mB$ under the square root in \eqref{correct}. We obtain distortion $\gtrsim k\sqrt H$, as required for Theorem~\ref{order}.

\subsection{A matching price for many bands}

Take a subsequence with $h\to h_0$ and $t/\sqrt M\to c\in[0,\infty]$, where $t\to\infty$. At $c=\infty$ the unrestricted lower bound suffices. Otherwise fix a small mesh $\Delta=1/K$ with $K$ an integer and a slack $\eta>0$. Use bands ending $\lfloor m^{i\Delta}\rfloor$ slots after a fixed head of length $r$, for $i=1,2,\dots$ with $i\Delta\le1-h_0-\Delta$. The first band starts immediately after the head. Set
\[
 a_i=\lfloor(h_0-i\Delta)/\Delta\rfloor,\quad
 D=\lceil(1+\eta)t/\Delta\rceil,\quad
 \xi=D^{-1/2},\qquad s=\lceil m^{1-h_0-\Delta/2}\rceil.
\]
All costs are positive. For fixed mesh $\sigma\to1$. With actual ballot ranks $j$ in the harmonic sums,
\[
 A_i=\alpha_i\sum_{j\ \text{in band}\ i}1/j
       \sim \frac{M}{t^2}\frac{\Delta(a_i\Delta)^2}{(1+\eta)^2}
       =:H_i,\quad H=\sum_i H_i,\quad V=V(H/4).
\]
Here $H_i$ depends on $m$. When $c=0$, $H$ diverges, so take the empty head and $y=1/2$. Otherwise take a fixed finite optimizer $x_1,\ldots,x_r$ for the positive limiting argument of $V$, with $y=(1-X_r)/2>0$. In either case \eqref{mix} holds with relative error $o(1)$, using $H$ in $D_l'$.

Choose
\[
        \lambda=k/\sqrt V,\qquad
        N_l=\lceil\lambda D_l'\rceil,\qquad
        q_i=\lceil\lambda y H_i\rceil .
\]
Use independent uniform choices from disjoint groups of $N_l$ members in head position $l$. Each $q_i=m^{h_0+o(1)}$ and the blocks and groups together use $o(m)$ names. In particular the deal exists. Since $b_i/q_i\le\exp(-(\Delta-o(1))M a_i)$, \eqref{deal} holds with $p_*=\exp(-(\Delta-o(1))MD)$. The slack implies \eqref{tv} is smaller than any inverse polynomial in $m$. Complete the ballot with all ordinary names followed by the remaining block and group names.

For each head member of group $l$ use weight $x_l$ on the reference rankings. Pay $B$ uniformly through $l$ when shown and long otherwise. For each block use weight $y$ on its altered rankings, targeting its hidden member. Pay $B$ uniformly through $j$ on a mark at $j$ and long otherwise. As before a long payment spreads one unit through the last ordinary name. By \eqref{mix} the sum of weights and the weighted benchmark in expectation satisfy
\[
 W=\sum_l x_l N_l+y\sum_i q_i=(1+o(1))\lambda V,\qquad
 \text{benchmark}\ \ge\ B\left(\sum_l x_l/l+y\sum_i A_i\right)
                      =(2+o(1))BV .
\]

Fix the hidden vector. Each name has weighted mean utility, summed across tests, at most $(1+o(1))B/\lambda$. Here are the column bounds.
\begin{itemize}
\item An ordinary name gets at most $W/(m-o(m))\sim B/\lambda$. A special name gets $o(B/\lambda)$ from long payments since its probability of being shown under any test is at most $1/N_l$ or $b_i/q_i=o(1)$.
\item A head member in group $l$ gets at most $B(\sum_{j\ge l}x_j/j+y\sum_i A_i)/N_l$ from short payments by independence, at most $(1+o(1))B/\lambda$.
\item The mark of its own block gives a hidden member in band $i$ exactly $By A_i/q_i$ in weighted short utilities. On any other mark, a fixed member in this band is displayed earlier with probability at most $b_i/((q_i-1)s)$. All such payments sum to at most $By(\sum_j A_j)b_i/((q_i-1)s)=o(B/\lambda)$ because $b_i/s$ tends polynomially to zero. A decoy of the marked block cannot precede the target on that mark.
\end{itemize}

In each test the expected maximum discrepancy of empirical utilities from their conditional means is $O(B\sqrt{M/n})$ by Hoeffding. Its weighted cost is $o(B/\lambda)$ since $n\ge Y$ grows faster than every polynomial. Only after this replacement substitute the common reference winner law conditional on the hidden vector. By \eqref{tv} the cost averaged over that vector is again $o(B/\lambda)$. The column bounds now apply to a single lottery. Thus distortion is at least $(2-o(1))k\sqrt V$.

Let the mesh and slack decrease to zero after taking the subsequential limit. The sums $\sum_i\Delta(a_i\Delta)^2$ converge to $\int_0^{1-h_0}(h_0-u)^2\,du$, including when the integrand at the upper endpoint is positive. The omitted length is at most $2\Delta$. For $c=0$ compare relatively using $V=H/4$ eventually. Otherwise use continuity. This proves the equivalent in Theorem~\ref{sharp}. The strict inequality $V(L)>C$ at $L>0$ and \eqref{correct} for bounded log ratios give its endpoint criterion.

This also completes Theorem~\ref{order}. Indeed an unbounded loss relative to its asserted simultaneous achievable order would have a subsequence with bounded $\ln(1+Y)/M$ or one on which it diverges. The former is covered by Section~\ref{size}, the latter by Theorem~\ref{sharp} since $T_*=R$ there. This subsequence argument gives constants uniform in population size.

\section{A finite population multiplier suffices}\label{pilot}

We now allow interaction. Suppose $Y\ge a k^2 M$ for a sufficiently large \emph{fixed} $a$. To achieve $(\kappa+o(1))k$ we do not need uniform estimation to vanishing scaled error. An initial list accurate to a small constant will suffice. Later we can tolerate errors controlled in expectation for each name separately.

Fix a desired positive slack. Write $l=\sqrt C$, and choose $u$ just above $\sqrt C$. We will cover all benchmarks before normalization at total mass at most $(l+u+\text{slack})k$. Split respondents independently by labels, reserving fixed positive probabilities for a pilot, for tail questions, and for a fixed number of subsequent head steps. The pilot and tail probabilities can be fixed independently of the slack.

\para{The tail}
Fix a head cutoff $J$, one below a power of two. From $r=J+1$ through dyadic $r$ up to $L R$, with $L$ a large fixed constant, repeat Section~\ref{large} using $d=1$, $u_r=r^{7/8}/k$ and the same assignment probabilities up to a fixed factor. The exponents are at least a fixed multiple of $a r^{1/2}M$, enough for all bands by taking $J$ large. The first and second purchases each cost $O(k r^{-3/8})$ per band. The uniform cost of compensating unpaid occurrences is at most $m B \sum_{r>J} u_r/r=k\sum_{r>J} r^{-1/8}$ over dyadic $r$. Later ranks cost at most $k/L$ by prefix coverage. Choose $J,L$ large for the desired slack. For all large $m$ these ranks are within the ballot. The tail uses two waves and can run alongside the head.

\para{An initial list}
Let $h_{ia}=1/j$ if $a$ has rank $j\le J$ on row $i$, zero otherwise. Define
\[
           w_a=\frac{k}{n}\sum_i h_{ia},\qquad H_J=\sum_{j\le J}1/j .
\]
Use the truncated reciprocal-rank bit from Section~\ref{size} on the pilot label of probability $p>0$. Multiply by $k/p$ and average over all voters, counting unassigned voters as zero. The range is $O(k/(p\eps))$ with a constant independent of $J$. Choose $v=\sqrt C/8$. For a sufficiently large fixed $a$ the simultaneous errors are at most $v$ with probability $1-o(1)$ by Hoeffding and a union bound. This choice of $a$ is independent of the slack.

List all names estimated at least $2v$. On success this list is contained in the deterministic set $\mathcal W=\{a:w_a\ge v\}$ of size at most $kH_J/v$. Every omitted name has $w_a\le3v<u$. Separately pay one unit to each name estimated above $P$, where $P>2v$ is fixed large enough to make the resulting cost at most $kH_J/(P-v)$ within the desired slack. Every remaining listed name has $w_a\le 2P$. Impose these list and payment caps before continuing.

\para{Head steps}
Use the remaining list and one dummy. Initialize $q$ uniformly there. At each of $N$ steps form $y=lkq$, assigning zero to all other names. For each listed name still in the iteration consider
\begin{equation}\label{headscore}
                  v_a(y)=\frac{k}{n}\sum_i h_{ia}\pos{1-y(P_i(a))}.
\end{equation}
The dummy's score is zero. By \eqref{trial}, $q\cdot v(y)\le C/l$. Estimate the scores using fresh labels of fixed probabilities $p_t>0$ summing to at most the reserved fraction. A voter assigned to step $t$ selects a rank uniformly from the first $J$ and returns a sign with conditional mean
\[
             \rho Z_{a} h_{ia}\pos{1-y(P_i(a))}
\]
for the name $a$ in that rank, where the public sign vector is fresh. For a given name multiply the reply by its sign and by $kJ/(p_t\rho)$, then average over the electorate, counting unassigned rows as zero. Conditional on assignments and all preceding answers, the mean is the sum in \eqref{headscore} restricted to that label and divided by $p_t$. Set estimated scores to zero when $y_a\ge1$ and clip the others to $[0,2P]$. Multiply weights by $\exp(\eta\widehat v_a)$ and renormalize.

\para{Why the assignments work}
Conditional on assignments the later list is data dependent, so we verify the assignment errors uniformly before conditioning on any answer. For each deterministic name with $w_a\le2P$, at most $2PJn/k$ voters contribute. Round the coordinates of $y$ down to multiples of a small fixed $\zeta>0$. On each relevant prefix the positive part changes by at most $J\zeta$, hence the difference between full and assigned scores changes by at most $2PJ\zeta(1+1/p_t)$. The rounded vectors on $\mathcal W$ number $\exp(O(k))$, by allocating at most $lk/\zeta$ integer units among $O(k)$ coordinates. For each such vector, name and label, Hoeffding on contributing rows makes the failure probability at any fixed tolerance at most $2\exp(-c_0 n/k)$ for a positive constant $c_0$. Since $n/k\gg k$ this suffices jointly. Take the mesh small after fixing $J,P,\eta,N$ and the tolerances.

Condition on good assignments and pilot only. Given the past, the remaining fresh sign and reply noise has expected absolute error at most $O_{J,p_t}(k/\sqrt Y)=o(1)$ for each name. Clipping cannot increase error. Thus for any prescribed small $\omega>0$ both the error for each name and the $q$-weighted absolute error are bounded by $\omega$ in conditional expectation for large $m$.

\para{Why a fixed number of steps works}
The log normalizer divided by $\eta$ is at most $(1+O_P(\eta))q\cdot\widehat v$ by boundedness. Each name begins with probability at least a fixed multiple of $1/k$. Before any positive update it has $q_a<1/(lk)$, so its final probability is at most the larger of its initial probability and $\exp(2P\eta)/(lk)$. Thus its final to initial ratio is bounded by a constant independent of $N$ for $\eta\le1$. Comparing logs gives, for every retained name,
\[
         \E\,\overline{v_a(y)}
          \le (1+O_P(\eta))(C/l+\omega)+\omega+O_{J,P}(1)/(\eta N).
\]
Choose $\eta$ small, $N$ sufficiently large and $\omega$ small to put this below $u$. Convexity gives the same bound at the average measure. Send dummy mass to uniform. Omitted names already have scores at most $u$ and separately purchased names have no shortfall.

Average the head estimate over the event $G$ of good assignments and a good pilot. Given this event, each benchmark's fixed head utility is covered in expectation up to $Bu/k$ by \eqref{charge}. Pay $Bu/k$ per name, costing $ku$. For the same benchmark let $H$ denote tail success. We only need $\pr(H^c\mid G)\le\pr(H^c)/\pr(G)=o(1)$. This need not hold at every specific assignment and pilot outcome. These utilities sum over disjoint sets of rows. Nonnegative welfare off the events and deterministic total normalization give the claimed upper bound. Each voter answered at most once. For any diverging wave allowance let the fixed slacks decrease sufficiently slowly, by a diagonal choice.

\section{What a fixed number of waves can reveal}\label{history}

We separate the obstruction from the sufficient population bound. In this section and the next we \emph{drop} the restriction $B\le m^{1-\delta}$. We take $B\ge1$, $0<\eps\le1$ as above.
\begin{prop}[Fixed depth]\label{no-power}
Fix an integer $w\ge2$ and $0<\theta<2^{1-w}$. Suppose
\[
          k=o(m),\qquad n/(k\ln m)\longrightarrow\infty,
          \qquad Y\le k^{2+\theta}.
\]
Then $\liminf\dist_w/k>\kappa$.
\end{prop}

We first prove a statement about the winner alone. It uses the upper bound on $Y$ but no minimum electorate size. Put $L=w+1$. Take disjoint groups of even sizes $K_i\asymp k$ for the first $L$ positions. In each group make known pairs, assigning opposite fair signs to each pair independently. Denote the resulting sign arrays by $s_i$. Draw these once for the election. Conditional on the signs, draw independent ballots. The names $a_i$ in the first $L$ positions have density relative to independent uniforms
\begin{equation}\label{pairs}
       1+\beta s_1(a_1)+\alpha\sum_{i=1}^{L-1}s_i(a_i)s_{i+1}(a_{i+1}),
            \qquad 0<\beta<1/4,\qquad 0<w\alpha<1/4 .
\end{equation}
The density integrates to one and lies between $1/2$ and $3/2$. Complete each ranking by any fixed kernel given these displayed names, with no other access to the signs. The interactions in \eqref{pairs} are additive. Averaging out one endpoint of an edge deletes that term without creating any longer interaction.

\begin{lem}\label{blind}
For every $w$-wave lottery, allowing revisits,
\[
                \E[\one_{\{W\text{ in group }L\}}s_L(W)]=o(1).
\]
\end{lem}

\begin{proof}
We control the change in the probability of a history when just the pair containing the eventual winning name is flipped. A bound only on the number of bits learned about the whole sign vector would allow accurate knowledge of one selected sign.

\para{Conditional likelihoods}
Fix all public coins and a possible earlier history. Given the signs, posterior rankings are independent across citizens by the likelihood factorization. This remains true with persistent local states after integrating each person's own coins. The next replies therefore have product law. For one row let $A(x)$ be the earlier reply likelihood at ranking $x$ relative to a fixed ranking. Let $B_y(x)$ be the likelihood through the next reply $y$, again relative to that ranking. Both lie in $[\exp(-\eps),\exp(\eps)]$. With respect to that ranking's conditional next-reply law $\mu$, the conditional density for a row originally drawn from $P$ is
\[
                               P B_y/(P A)
\]
where applying a distribution denotes integration. This uses the whole preceding personal history even at a revisit. A nonparticipant gives a constant reply.

Put $f_0=(A-1)/(2\eps)$ and $f_y=(B_y-1)/(2\eps)$. These have modulus at most one and depend on the signs only through the fixed history and questions. For two original row laws $P,Q$ the conditional chi-squared divergence in either direction is bounded by a universal constant times
\begin{equation}\label{cond}
 \eps^2\left(((P-Q)f_0)^2+\int ((P-Q)f_y)^2\,d\mu(y)\right).
\end{equation}
Indeed all four integrals in the two ratios lie in $[1/3,3]$. Subtracting ratios costs at most three times the numerator difference plus 27 times the denominator difference, and the comparison density is at least $1/9$. For a flip of the last pair the total absolute difference of the original row laws is $O(1/k)$, so the one-row log ratio is $O(\eps/k)$ pointwise.

\para{A comparison history}
Let $\mathsf P$ denote the actual experiment including the hidden signs. In a comparison law $\mathsf Q$ keep the same prior and at wave $j$ use the conditional reply formula above with all edges of index $i\ge j$ deleted from \eqref{pairs}. Evaluate the full preceding likelihoods at the given history, even though the preceding transitions used other truncations. This defines normalized conditional laws, hence a joint law. Its history through wave $j-1$ depends on at most arrays $1,\ldots,j-1$. Thus under $\mathsf Q$ all arrays from $j$ on remain independent and fresh conditional on that history and the earlier arrays.

At such a history consider a fixed test from \eqref{cond}. A removed edge gives a bilinear form in independent fair pair signs from two fresh arrays, with $O(k^2)$ coefficients bounded by $O(1/k^2)$ by averaging other positions. A specified last-pair flip in the true model gives a linear form in the preceding array, with $O(k)$ coefficients bounded by $O(1/k^2)$ after fixing the flipped sign. The preceding array is still fresh since $j\le w$. For $u\ge2$, the respective $L^{2u}$ bounds are
\[
                         O(u/k),\qquad O(\sqrt u/k^{3/2}).
\]
Indeed a fair sign sum has $L^{2u}$ norm at most a constant times $\sqrt u$ times the Euclidean coefficient norm by its subgaussian tail. Apply twice for the bilinear form, using the triangle inequality in $L^u$ on the sum of squared row forms. The constants may depend on the fixed groups' scale ratios and $w$.

Sum the conditional divergences of the $n$ replies in this wave, first comparing $\mathsf P$ with $\mathsf Q$, then comparing the true model with a specified last-pair flip at the same history. By \eqref{cond}, integration and the triangle inequality, the respective $L^u(\mathsf Q)$ bounds on these two sums are
\begin{equation}\label{mom}
                           C_* Y u^2/k^2,\qquad C_* Y u/k^3 .
\end{equation}

\para{Changing the history law}
Set $b_0=0$ and recursively
\[
 u_j=2b_{j-1}+20\ln k,\qquad
 b_j=b_{j-1}+3C_*Y u_j^2/k^2+10\ln k.
\]
We show with $\mathsf P$-probability $1-o(1)$ the log likelihood ratio of signs and history through each $j$ relative to $\mathsf Q$ is at most $b_j$. Given the preceding bound, exceeding three times either estimate in \eqref{mom} at $u_j$ costs at most $\exp(b_{j-1})3^{-u_j}$ under $\mathsf P$, by Markov under $\mathsf Q$. This event is determined by signs and past. We can include every last-pair flip by a union bound over $O(k)$ pairs. On the complement the exponential moment of the wave log ratio under the true conditional law is $\prod_i(1+\chi_i^2)\le\exp(\sum_i\chi_i^2)$, by independence of next replies, with $\chi_i^2$ their conditional divergences. Markov gives the extra $10\ln k$ with failure at most $k^{-10}$. Induction proves the claim and simultaneously bounds the divergence sum for every flip by $3C_*Y u_j/k^3$.

For fixed $w$ we have $u_j\le k^{(2^{j-1}-1)\theta+o(1)}$ by the recursion. The flip sums are at most $k^{-1+2^{w-1}\theta+o(1)}$, polynomially small. Conditional on the signs and any such past, each true versus flipped wave log ratio is a sum of independent terms. Its mean is bounded by the divergence sum, its variance by a constant times that sum, using Lipschitz continuity of log on the bounded ratio range. Each term is $O(1/k)$. Bernstein's inequality with failure $k^{-5}$ gives an upper bound $o(1)$ on this log ratio. Union bound over the pairs and fixed waves. Outside a set of $\mathsf P$-probability $o(1)$ every last-pair flip therefore has full likelihood ratio in the required direction at most $1+o(1)$.

On good outcomes with a positive last-group winner, flip its pair and keep the same transcript and winner. The map is injective since the winning name determines the flipped pair. The sign priors agree. Thus the chance of a positive winner in that group is at most $(1+o(1))$ times the chance of a negative one plus $o(1)$. Interchange the signs for the reverse bound. No extra factor counting possible winners is paid.
\end{proof}

\section{Why sharp welfare must follow the signs}\label{chain}

We now prove Proposition~\ref{no-power}. Suppose along a sequence a $w$-wave rule has distortion $d_m\le(\kappa+o(1))k$. Take a fixed $r\ge L$ and \eqref{group}, and put
\[
            \lambda=k/\sqrt{C_r},\qquad
            K_i=(1+\zeta)\lambda D_i+O(1)
\]
rounded to even integers with fixed $0<\zeta<1/4$. Use \eqref{pairs} for the first $L$ groups, independent uniform members for the remaining groups through $r$, then the ordinary names, then all unused members. The enlargement by $1+\zeta$ will force expenditure on ordinary names. With the original sizes buying the first group alone could already meet the critical guarantee on these tests.

Multiply election probabilities by $d_m$ to give masses $z_a$ at the realized profile. Let $u_i$ be the expected group mass divided by $K_i$, and $v_i$ the expected sign-weighted group mass divided by $K_i$ for $i\le L$. Average over signs as well as voters. Put $s=\lambda\E[\text{ordinary mass}]/k^2$. By Lemma~\ref{blind} and the total mass,
\begin{equation}\label{total}
 v_L=o(1),\qquad |v_i|\le u_i=O_r(1),\qquad
 d_m/\lambda=(1+\zeta)\sum_i D_i u_i+C_r s+o(1).
\end{equation}

For each member $a$ of group $i$, pay $B$ through $i$ uniformly when shown and long otherwise. Compare to $a$, multiplying the coverage inequality by $iK_i/B$. Average over members of a fixed sign $t=\pm1$ for $i\le L$, or all members for $i>L$. Long payments to ordinary names cost at most $(1+\zeta)i D_i s+o(1)$ on this scale. Payments to special names from long rows cost $o(1)$ since each is shown with frequency $O_r(1/k)$ with high probability.

To evaluate short payments, first average the tests within the sign class. The self term involves each name's frequency separately. For an earlier group the relevant frequency is that of an earlier member jointly with \emph{the class} at position $i$. All nonzero frequencies just described have conditional expectations of order $1/k$, uniformly for fixed $r$ by \eqref{pairs}. Chernoff gives simultaneous vanishing relative errors with failure $o(m^{-3})$ since $n/(kM)\to\infty$. For instance take relative tolerance $(kM/n)^{1/4}$. The exponent is then of order $\sqrt{Mn/k}$, which dominates $\ln m$ even after a union bound over the $O_r(k)$ frequencies. Hence these frequencies can be replaced by their means while keeping realized lottery masses. After class averaging the scaled sum is $O_r(1)$, since the class size is of order $k$, each coefficient is $O_r(1/k)$ and total mass is $O(k)$. Failure costs $o(1)$ even with the crude scaled bound $O_r(k^2)$. This step avoids needing vanishing relative error for individual pairs at the threshold.

For the first group the scaled benchmark is $1+\beta t$ and the scaled short payment is $(1+\beta t)(u_1+t v_1)$, up to vanishing errors. For later groups integrate \eqref{pairs} over the unmentioned positions. The first bias contributes $\beta v_1$ even for $i=2$. Only the immediately preceding group contributes a pair term. Consequently
\begin{align}
 (1+\beta t)(1-u_1-t v_1)&\le (1+\zeta)D_1 s+o(1),\label{first}\\
 1-\sum_{l\le i}u_l-\beta v_1-t(v_i+\alpha v_{i-1})
                       &\le(1+\zeta)iD_i s+o(1) \quad(2\le i\le L).\label{next}
\end{align}
For $i>L$ omit the last signed term. Pass to limits of the finitely many bounded variables at fixed parameters. Write
\[
      c_i=(1+\zeta)i D_i s-1+\sum_{l\le i}u_l+\beta v_1,
                 \qquad E=\sum_i (x_i/i)c_i .
\]
Both signs in \eqref{first}--\eqref{next} give $c_i\ge0$,
$c_1\ge|v_1-\beta(1-u_1)|$ and $c_i\ge|v_i+\alpha v_{i-1}|$ for $2\le i\le L$. Starting from $v_L=0$ and moving backwards gives
\begin{equation}\label{back}
              |v_1|\le C_L' E,\qquad
              \beta|1-u_1|\le C_L'' E .
\end{equation}
These constants are uniform in $r$ and $\beta$ since $\alpha$ is fixed and the first $L$ optimizer entries are bounded below.

By expanding $E$ and using \eqref{group}, its value is $(1+\zeta)C_r s-2C_r+\sum_i D_i u_i+D_1\beta v_1$. Using \eqref{total},
\[
 E\le\frac{2\sqrt{C C_r}-2(1+\zeta)C_r+
                     ((1+\zeta)^2-1)C_r s}{1+\zeta}
                     +D_1\beta v_1 .
\]
Fix $\beta>0$ small enough that the last term is at most $E/2$ in modulus. If $s\le1/2$, the fraction is strictly negative at any fixed $\zeta$ for large enough $r$. Hence $s>1/2$. But $s$ is bounded uniformly by \eqref{total}, so $E=O_L(\zeta+C-C_r)$. Now
\[
                  1-u_1=(1+\zeta) D_1s+\beta v_1-c_1 .
\]
The right side stays bounded below by a positive constant when $\zeta$ is sufficiently small and then $r$ sufficiently large. The left side can be made arbitrarily small by \eqref{back}. This contradiction excludes any sequence approaching $\kappa$, proving the positive gap. For Theorem~\ref{depth}, $n\ge Y\ge a' k^2 M$ supplies the required frequency concentration. Apply the proposition on any bounded-wave subsequence, allowing two waves as a relaxation if necessary. The construction in Section~\ref{pilot} supplies the other direction.

\section{Arbitrary ratios of voter stakes}\label{scale}

For $B$ close to $m$, taking a union bound over $m$ names can change the answer by an unbounded factor. Two logarithms must now be distinguished. Put
\[
          R_+=\max(1,R),\qquad F=\ln(2+R),\qquad
          A_+=\eps\min\{n,\sqrt{nF}\}.
\]

\begin{thm}[All stake ratios]\label{allstakes}
For every $B\ge1$, with absolute comparison constants,
\[
 \Gain_\infty\asymp\Gain_2\asymp T_+
       :=\min\left\{R_+,1+\frac{A_+/B}{\ln(2+A_+/B)}\right\},
\]\[
 \Gain_1\asymp\min\left\{T_+,\frac{R_+}{\sqrt F}
                                    \left(1+\frac{\ln(1+Y)}{M}\right)\right\}.
\]
Suppose now that $R\to\infty$. The equivalent in Theorem~\ref{sharp} still holds for $t\to\infty$. Its endpoint condition becomes $\ln(1+Y)/(M\sqrt F)\to\infty$. In this same range $R\to\infty$, Theorem~\ref{depth} holds with $k^2 F$ in place of $k^2 M$, with no condition on $t$ beyond its stated population hypotheses. The constructive bounds still use at most one bit.
\end{thm}

For example, $B=m/(\ln m)^2$ gives $R=\ln m$. At fixed positive privacy the population needed for distortion of order $k$ with two waves has order $m^2\ln\ln m/(\ln m)^2$, whereas the \emph{log} population in one wave has order $(\ln m)\sqrt{\ln\ln m}$.

\subsection{The comparison with a crowded electorate}

First $\Gain_\infty=O(R_+)$. When $n<k$ use the pointwise $BT\ln T\lesssim n\eps$ from Section~\ref{size} for large guaranteed gain $T$. Otherwise use the balanced grouping there with $g=\min\{\lfloor k\rfloor,m\}$ groups. The gain is at most $m/g+2g/B$ by taking a least likely favorite with at least $n/(2g)$ supporters. This also covers $B>m$. Uniform choice suffices for bounded $R$. In proving the logarithmic restriction we may take $T,R\to\infty$. For $B\le R$ one has $M\le3\ln R$ and \eqref{rare} suffices. Suppose $B>R$. Put
\[
                 p=4/(BT),\qquad s=\lceil12F/\ln T\rceil,
                    \qquad q=\lfloor1/(sp)\rfloor .
\]
Here $s\ge2$, $sp=o(1)$ and $q\asymp BT/s$. Choose a uniform set of $q$ names and designate one member uniformly as target. On each row assign probability $sp$ to each of the other members, using a ranking putting that member first and otherwise depending only on its identity. Assign probability $0,p,sp$ respectively to the analogous target ranking in three different experiments. Use a fixed background ballot for all remaining probability. Conditional on the chosen set and target, draw the rows independently.

The first experiment depends only on the other $q-1$ members, so averaged over labels the target wins with probability at most $1/(m-q+1)$. The third experiment depends only on the set, so this probability is at most $1/q$. The middle experiment gives the target probability at least a constant times $T/m$, by paying $B$ on its own component and a unit uniformly on all remaining rows as in Section~\ref{size}.

At a fixed transcript including public randomness, write $f_0,f_1,f_s$ for one person's reply likelihood averaged under these three row laws. On common support $u=f_s/f_0=1+O(sp\eps)$ by lifetime privacy. Since $f_1/f_0=1+(u-1)/s$, put $y=(u-1)/s$. Eventually $s|y|\le1/2$. In this range
\[
  (1+y)^s\le 1+sy+s^2y^2\le (1+sy)(1+2s^2y^2).
\]
For the first inequality, the terms from degree two on have absolute sum at most $(s|y|)^2$ by the binomial theorem and $\sum_{l\ge2}1/l!\le1$. Taking logs and dividing by $s$ gives
\[
       \ln(f_1/f_0)\le s^{-1}\ln u+O(sp^2\eps^2).
\]
Multiply over voters and apply H\"older on the target election event, over labels and complete transcripts jointly. Thus
\[
              T\lesssim \exp(O(sYp^2))
           \left(\frac{m}{m-q+1}\right)^{1-1/s}
           \left(\frac{m}{q}\right)^{1/s}.
\]
As $m/q=O(R^2s/T)$ with $s=O(F)$, its logarithm is at most $3F$ eventually. Also $q/m=O(T/(sR^2))=o(1)$. The final factor costs at most $T^{1/4}$, so $BT\ln T\lesssim\sqrt{YF}$. This proves the improved necessity even with revisits. Using one as an upper bound on the target's probability in the third experiment would lose the improvement.

\subsection{Paying per occurrence}

Shrink $T_+$ and round down as in Section~\ref{size}. Small gains through $R^{2/5}$ use the same capped products since $A_+^2\le YF$. For larger $T$ we have $Y\ge C_2 B^2T^2 F$ with $C_2$ as large as required. Use the same bands, assignment probabilities and thresholds as in Section~\ref{large}. For any one name the error probabilities for the first estimate and the second about the assigned counts are now $O(R^{-12})$, by increasing $C_2$. The latter holds conditional on assignments and first replies. The group size exceptions are negligible by binomial concentration.

For the first purchase, the expected number exceeding the threshold is $O(r/u_r)+O(mR^{-12})=O(r/u_r)$. For the second, given group size at most $2n\pi_r$, conditional expected size is $O(l/u_r)+O(mR^{-12})=O(l/u_r)$ by counting incidences. These absorptions use $m=BR^2$. Cap the purchases separately in each band by sufficiently large constant multiples of the respective bounds. An overflow replaces only that band's purchases by uniform padding. All other bands keep their own budgets. The same convention applies to the tail bands below. Head and tail use disjoint respondents, and neither discards its purchases because of a cap on the other. Markov's inequality makes the probability of either overflow in that band less than $1/10$. The analysis may draw the unused bits even after an overflow.

Fix a name of band frequency at least $u_r$. Let $D$ count its occurrences with fewer than $l$ true $\mathcal H$ members through it in the band. At each other occurrence, $l$ specified such members belong to $\mathcal P$ except with probability $O(rR^{-12})$. Thus every such prefix receives sufficient mass in expectation after doubling the purchase. Compensate the $D$ rows if $D<n u_r$. Otherwise at least $3\pi_r D/4$ of them receive the wave-two label with high probability. The benchmark belongs to $\mathcal L$ with high probability. On a given row the probability that a preceding name outside $\mathcal H$ enters $\mathcal L$ is at most $O(rR^{-12})$. Without conditioning on the assignments, the expected number of contaminated assigned rows among the $D$ is therefore $O(DrR^{-12})$. Thus the actual count is at most $\pi_r D/16$ by Markov with high probability. Hence at least $11n\pi_r u_r/16$ usable incidences remain and the second estimate suffices. Doubling the second purchase again ensures the required expected prefix mass. No simultaneous event across the field is used.

For the simultaneous fallback use reciprocal rank truncated after integer $T_1\le\min(T,R/\sqrt F)$. The harmonic sum costs $O(F)$, so the same expectation and cap argument permits a fixed large multiple of $BT_1 F$ purchases. At individual error probability $O(R^{-12})$, every name of truncated mean exceeding $1/(BT_1)$ receives sufficient expected mass after a constant increase. For the others pay a uniform unit for early ranks, and use one more uniform unit to cover all later ranks by prefix mass.

\subsection{Leading prices}

For one wave, \eqref{correct} gives $H\asymp F/D^2$ with the same $b,s,q$. This suffices for bounded $\ln(1+Y)/M$. For $t\to\infty$ pass to subsequences. Only $h\to1$ needs a new argument. Then $M I(h)\sim F/4$. If $t=O(\sqrt F)$ use Section~\ref{survey} with $J=\lceil R F\rceil$ instead of $\lceil R M\rceil$. The integral's endpoint increases beyond $1-h$ by $O(\ln F/M)$, a \emph{relative} $o(1)$, since $\ln F=o(\ln R)$ and the integrand is bounded below here. Keep $M$ in all truncations and in the minimum residual. The other error bounds persist, with $B=o(k)$ and $m/J=o(k)$. When $t/\sqrt F\to\infty$, use a fixed large multiple of $\sqrt F$ as design parameter instead, then let the multiple tend to infinity.

For the lower bound with bounded $t/\sqrt F$, pass to a subsequence on which this ratio converges. In place of the mesh of Section~\ref{hidden}, use a single band just after the fixed head. Take
\[
 b=\lfloor R/F^2\rfloor,\quad s=\lceil R/F\rceil,\quad
 a_1=1,\quad D=\lceil(1+\eta)t\rceil,\quad \xi=D^{-1/2}.
\]
The harmonic contribution is $H\sim F/((1+\eta)^2t^2)$. As before choose the empty head when this diverges and a finite optimizer for the limiting terminal coefficient otherwise. With $V=V(H/4)$, $\lambda=k/\sqrt V$ and $q=\lceil\lambda yH\rceil$, the ratio $q/k$ is bounded below by a positive constant and above by $O(\sqrt F)$. Hence $qs=o(m)$ and $\ln(q/b)\sim M$. The projection error is smaller than any inverse polynomial by the slack $\eta$. Earlier displays on other marks cost only $O(b/s)=o(1)$ relative to $B/\lambda$, using $q\ge\lambda yH$. All other column bounds and concentration arguments are unchanged. Let $\eta$ decrease to zero. This proves the equivalent and the one-wave order, by the same subsequence argument as before.

Finally let $Y\ge a k^2F$. Use the individual tail purchases above at thresholds $u_r=r^{7/8}/k$ for $J<r\le L R$ with fixed $L$ and desired prefix mass one. Error exponents are at least a constant times $a r^{1/2} F$. Take $J$ sufficiently large and double the purchases as above. Their cost can still be made arbitrarily small relative to $k$, including all compensations. This part gives an unconditional expected welfare guarantee on the tail rows of each benchmark.

For the head procedure of Section~\ref{pilot}, the probability of pilot error exceeding $v$ for any \emph{one} name is $O(R^{-12})$ for a sufficiently large absolute $a$. Thus with probability $1-o(1)$ at most $k/R^2$ names outside $\mathcal W$ enter the list, by $m=kR$ and Markov. The same bound applies to names below $P-v$ receiving the separate unit purchase. Increase both deterministic caps by this allowance. When the allowance is less than one this requires zero exceptions. The extra sets contribute log cardinality $o(k)$ by $\binom mj\le(em/j)^j$ for $1\le j\le k/R^2$. Thus the uniform assignment proof still works over all these supports, since $n/k\gg k$. Keep its accuracy requirement only for names with $w_a\le 2P$. In the analysis always intersect success of the assignment checks and both observable caps with the two bounds on exceptional counts. The protocol checks only the caps. Their success alone would not restrict the exceptional supports.

Even when names with $w_a>2P$ remain in the iteration, their estimated scores cannot exceed $2P$. For the log normalizer we need only an upper bound on their estimated contribution. \emph{Clipping the true score also} at $2P$ preserves the row upper bound, but by itself does not justify this estimate. For these names the expected positive estimation error is at most $2P$ times their total current $q$-mass. That mass is negligible for a different reason. The expected number of such retained names is at most $m O(R^{-12})=o(k)$. To bound each initial probability by $O(1/k)$ add $\lceil k\rceil$ dummy coordinates instead of one. This preserves the lower initial bound and all log comparisons. The bounded update factors over a fixed number of steps now give mass $O(1/k)$ per name throughout. Consequently these exceptional names cost $o(1)$ in expectation, including after conditioning on the assignment and pilot cap events of probability $1-o(1)$.

For each fixed name of $w_a\le2P$, the assigned and fresh estimates in the iteration retain their accuracy. Omission is harmless when $w_a\le3v<u$, and costs $o(1)$ in expectation otherwise. For $w_a>2P$ the expected uncovered score after the separate purchase is at most
$w_a\exp(-\Omega(a w_a^2 F))=o(1)$
on successful caps, by the pilot estimate on that name. Conditioning on the good events increases each nonnegative error estimate by at most a $1+o(1)$ factor. More explicitly, for a retained name of $w_a\le2P$, apply the log comparison of Section~\ref{pilot} conditionally on good assignments and the pilot. The extra term in the bound on the log normalizer at each step is at most a fixed multiple of the number of retained exceptional names divided by $k$. Average this inequality times the indicator that the particular name was retained. For names omitted or given one unit, use the preceding individual estimates instead. All these comparisons are conditional on the good assignment and pilot cap events. To remove the conditioning, keep the head welfare only on success. The head contribution of the fixed benchmark is deterministic, so this multiplies its guaranteed share by $1-o(1)$, with no additive term proportional to the largest $w_a$. Add the unconditional tail guarantee using separate labels and purchases, with a deterministic total mass including uniform padding. 
\para{Depth}
The remaining necessity is Proposition~\ref{no-power}. Indeed $R\to\infty$ gives $k=o(m)$ and $B=o(k)$. If $Y\ge a'k^2F$ with fixed $a'>0$, then
\[
                    \frac n{kM}\ge a'\frac{kF}M\longrightarrow\infty
\]
since $k\ge\sqrt m$. The same conditions justify the full-ranking comparison of Section~\ref{scalar}. The proof of the proposition uses powers of $k$ alone for history likelihoods and $k=o(m)$ for fitting the disjoint groups and leaving $m-o(m)$ ordinary names. It requires no power saving in $k/m$. This proves Theorem~\ref{allstakes}.

\section{Bounds on the population multiplier}\label{finiteprice}

How large must the fixed multiplier in Theorem~\ref{depth} be? The following bounds use different arguments on the two sides. They apply even when $R$ grows very slowly. Write
\[
 \mathcal I=4\sinh^2(\eps/2),\qquad
 \Phi(a)=v+C/v,\qquad v=\max\{a,\sqrt C\}.
\]
In particular $\Phi(a)=\kappa$ exactly when $0\le a\le\sqrt C$.

\begin{prop}\label{multiplier}
Suppose $R\to\infty$, $n\mathcal I/(k^2F)\to Z$ and $n\rho^2/(k^2F)\to Q$, with $Z,Q$ positive and finite, $\rho=\tanh(\eps/2)$ and $F=\ln(2+R)$. Then
\[
 \Phi\left(\sqrt{\frac2Z}\right)
 \le\liminf\frac{\dist_\infty}k
 \le\limsup\frac{\dist_\infty}k
 \le\Phi\left(\sqrt{\frac{\pi^3}{6Q}}\right).
\]
The upper bound holds with any diverging wave limit and one reply bit per voter.
\end{prop}

Thus $Z<2/C$ excludes the unrestricted leading coefficient, while $Q\ge\pi^3/(6C)$ suffices. There is a gap. We give the lower argument in some detail because the crowded experiment must now be compatible with another welfare test on exactly the same population.

\subsection{A less likely winner among many contenders}

Take $0<t<\sqrt{2/Z}$ and fix $s>1$ sufficiently close to one that $st^2 Z<2$. Put $p=t/k$, $q=\lfloor k/F\rfloor$ and
\[
  a=e^{-\eps}-1,\qquad b=e^\eps-1,\qquad
  v=sp+\tfrac12 s(s-1)p^2(a+b).
\]
Prepare any fixed background ranking per row. There is a pool of $f=m-O(k)$ names with a specified replacement ranking for each, putting that name first. Choose $q$ of these names uniformly and one of the $q$ as target uniformly. Independently on each row use the replacement for each nontarget in the set with probability $v$ each, the target replacement with probability $0,p,v$ in the three experiments respectively, and the background ranking with the residual probability. These choices are exclusive. We have $qv=o(1)$.

On a fixed complete path let $g_0$ be a voter's background reply likelihood, $g_*$ its target likelihood, and $f_0$ its likelihood under the first experiment. On common support define $X=(g_*-g_0)/f_0$. Lifetime privacy gives $g_*/g_0-1\in[a,b]$ and $f_0/g_0=1+O(qv\eps)$. Since $-ab=\mathcal I$,
\[
                 X^2-(a+b)X\le\mathcal I+O(qv\eps^3).
\]
Indeed the inequality without the error holds with $g_0$ in place of $f_0$ by the two endpoints. A uniform Taylor estimate gives
\[
 s\ln(1+pX)-\ln(1+vX)
 \le \tfrac12 s(s-1)p^2\mathcal I+
                O_s(p^2 qv\eps^3+p^3\eps^3).
\]
The linear term at order $p^2$ is why $v$ differs from $sp$. Summing the errors costs $o(F)$ since $\mathcal I\asymp\eps^2$.

The target wins with probability at most $1/(f-q+1)$ in the first experiment and $1/q$ in the third by symmetry of its designation. Multiplying likelihoods and applying H\"older as in Section~\ref{scale}, the middle winning probability $P_*$ satisfies
\[
 \ln(kP_*)\le -(1-1/s)F+(s-1)t^2 ZF/2+o(F),
\]
using $\ln(k/q)=o(F)$. Hence $P_*=o(1/k)$. The bound concerns a single sampled name, even under repeated contact.

\subsection{Two welfare tests on the middle experiment}

The pool and the candidate groups enforce two simultaneous requirements, as in the trusted-collector comparison of \cite{trusted}. The likelihood argument that forces a small winning probability is different here. We give both welfare tests in full.

Suppose a sequence of rules guarantees a share $c/k$ for some $c>0$. Use the optimizer in \eqref{group} with fixed length $r$. For each $z>0$ fix groups of $K_i=\lceil z k D_i\rceil$ names on the first $r$ positions of the background, balanced by cycling through each group. All other names form the pool, placed immediately after those positions, followed by the remaining group names. Put the pool before all groups on every replacement ballot.

Let $U$ be the average winning probability of the pool in the middle experiment. Pay $B$ on the target on its own replacement rows. On every other row spread one unit through the end of the pool. The benchmark earns at least $Bp$ in expectation. The elected name earns at most
\[
                Bp e^\eps P_* + U/f + O_r(1/(kf)).
\]
The first term follows by forcing one row to its target replacement as in Section~\ref{size}. The last uses balanced frequencies and $n/k\to\infty$. Since $k^2=mB$, this gives $U\ge ct-o(1)$.

For each member of group $i$ use test weight $x_i$. Pay $B$ uniformly through position $i$ when displayed there on a background row, one unit through the end of the pool otherwise. The sum of weighted benchmarks in expectation is at least $(1-qv)2BC_r$. At any realization a pool name earns at most $\sum_i K_i x_i/f=(z C_r+o(1))B/k$ in weighted mean utility. A member of group $i$ earns at most
\[
        (1/K_i+1/n)\left(BD_i+\sum_j K_j x_j/f\right)
                 \le (1/z+o(1))B/k.
\]
The same $U$ therefore satisfies
\[
                         2C_r c\le U z C_r+(1-U)/z+o(1).
\]
At $z=1/\sqrt{C_r}$ we recover $c\le 1/\kappa$ on letting $r$ grow. For $t>\sqrt C$ the desired $c\le1/\Phi(t)$ follows already if $ct\le1/2$. Otherwise we have $ct\le1$ and may use the lower bound on $U$ for every $z<1/\sqrt{C_r}$. Minimize at $z=\sqrt{(1-ct)/(C_r ct)}$, by a limit if $ct=1$, to obtain $C_r c^2\le ct(1-ct)$. Let $r$ grow and then $t$ tend to $\sqrt{2/Z}$. This proves the lower bound.

\subsection{A pilot with a controlled variance}

Write $S_J^2=(\pi/2)\sum_{j\le J} j^{-2}\le\pi^3/12$. Fix $u>\sqrt{\pi^3/(6Q)}$ and $l>C/u$. Run the procedure of Sections~\ref{pilot} and~\ref{scale} at trial mass $lk$, paying $Bu/k$ per name for the shortfall. Choose a pilot fraction $p_0<1$ close enough to one, a list threshold $u_0<u$ and $v_0>0$ small enough that
\[
          0<v_0<u_0,\qquad p_0 Q(u_0-v_0)^2>\pi^3/6 .
\]
Reserve positive fractions of the voters for the tail and the iterations. At any fixed such fractions, taking the tail cutoff $J$ sufficiently large again makes the tail cost arbitrarily small relative to $k$, since the exponents grow at least as a positive constant times $r^{1/2} F$.

Give each pilot voter an independent public vector $Z_i$ of standard normal coordinates. Send a sign $X_i$ of conditional mean $\rho\,\operatorname{sign}\langle Z_i,h_i\rangle$ using the truncated reciprocal rank vector of Section~\ref{pilot}. By Gaussian projection $\E X_i Z_{ia}=\rho h_{ia}/S_J$. Estimate $w_a$ by the sum of $X_i Z_{ia}$ on the pilot times $kS_J/(np_0\rho)$. Each summand including the label has variance at most $p_0$ and uniformly bounded third absolute exponential moment near zero. For each fixed $b>0$,
\[
       \Pr(|\widehat w_a-w_a|\ge b)
       \le 2\exp\left(-(1-o(1))p_0 Qb^2 F/(2S_J^2)\right).
\]
Indeed use a Chernoff exponent $b\rho/(k S_J)$ of either sign per centered summand. The cubic remainder is negligible relative to the quadratic bound. Only public randomness is continuous.

List at threshold $u_0$. Pay separately one unit to each name estimated above a fixed large $P>u_0+v_0$. The two cutoffs require different error estimates.
\begin{itemize}
\item For a name with $w_a<v_0$, either inclusion requires an error of at least $u_0-v_0$. Thus its probability is $O(R^{-1-2\xi})$ for some $\xi>0$.
\item For $v_0\le w_a<P-v_0$, the separate payment may require an error of only $v_0$. Its probability is $O(R^{-\eta})$ for some $\eta>0$. There are at most $kH_J/v_0$ such names since $\sum_a w_a=kH_J$.
\end{itemize}
Decrease $\xi$ to ensure $2\xi<\eta$. Since $m=kR$, the expected number of list entries below $v_0$ and that of separate payments below $P-v_0$ are each $O(kR^{-2\xi})$. Allow $k/R^\xi$ extra names on each cap. Markov gives success probability $1-o(1)$ for both exceptional counts to respect these allowances. As before we analyze their intersection with good assignments and both cap checks. The exceptional counts need not be observed. The deterministic caps before these additions are $kH_J/v_0$ and $kH_J/(P-v_0)$, respectively. The additional supports contribute log cardinality $O(kR^{-\xi}(1+\ln R)+\ln(k+1))=o(k)$. The separate payments cost an arbitrarily small multiple of $k$ by first choosing $P$ large.

For each fixed name with $u\le w_a\le2P$ the chance of a miss tends to zero. For $w_a>2P$, the Chernoff estimate at fixed deviation $P$ alone need not beat $k$. Use instead a bound $\exp(-\Omega(w_a^2 F))$ on missing this separate payment, before checking the caps. Indeed the summands are bounded in absolute value by standard Gaussian magnitudes, so their centered moment generating functions are bounded by $\exp(C_0 t^2)$ at all real $t$ for a universal $C_0$ (use the Taylor estimate near zero and integrate the envelope elsewhere). The missed score $w_a$ times this probability is uniformly $o(1)$, which suffices on the good cap events. This also bounds the expected number of unpurchased heavy names by $o(k)$ for large $P$.

Use the dummy coordinates and the conditional log comparison of Section~\ref{scale}. The only change to the score bound is $q\cdot v(y)\le C/l<u$. Thus all uncovered head contributions are paid up to arbitrary slack. The total mass is at most $(l+u+o(1))k$ after decreasing the slacks. Let $l\downarrow C/u$ and optimize over $u$, taking boundary values by limits. This proves the upper bound.

\section{Tests for a finite population}\label{explicit}

Given $n,m,B,\eps$ and a proposed welfare gain $T$, one can test both an obstruction and a two-wave construction without choosing unspecified constants. The construction uses random normalization to charge the expected number of purchases. The tests can be conservative.

\subsection{A necessary test allowing all waves}

Put $x=e^\eps$. Choose a real $s>1$, $p>0$ and an integer $1\le q\le m$ with $qsp\le1$. Write
\[
 h_-=\max\{x^{-1},1-sp(x-1)\},\quad h_+=\min\{x,1+sp(x-1)\},\quad
 K=\max_{h\in\{h_-,h_+\}}\frac{1+(h-1)/s}{h^{1/s}} .
\]
Then
\begin{equation}\label{freelower}
                   \Gain_\infty\le\frac{1-p}{Bp}+
           \frac{m x K^n}{(m-q+1)^{1-1/s}q^{1/s}}.
\end{equation}

Indeed, use the crowded experiment of Section~\ref{scale}. Among a uniform set of $q$ names designate one uniformly as target. The others each have replacement probability $sp$ on each row. The target has probability $0,p,sp$ in the three experiments. Use independent rows given the designations. Pay $B$ to the target on its own rows and one unit uniformly elsewhere. If $P$ is the middle probability of electing it, its expected average welfare is at least $Bp$. The lottery earns at most $BpxP+(1-p)/m$ by forcing one target row as before. Any attainable gain therefore satisfies $T\le mxP+(1-p)/(Bp)$.

On a path with positive likelihood let $h=f_s/f_0$ for a given voter. Since the row likelihoods have pairwise ratios at most $x$,
\[
             1/x\le h\le x,\qquad |h-1|\le sp(x-1).
\]
For the second bound take the difference between the target and background likelihoods, divide by $f_0$ and multiply by $sp$. The expression defining $K$ decreases up to one and increases thereafter. Thus $f_1/f_0=1+(h-1)/s\le K h^{1/s}$. Multiply on each path and use H\"older including random designations and public coins. The first and last election probabilities for the designated name are at most $1/(m-q+1)$ and $1/q$. This proves \eqref{freelower}.

\subsection{A sufficient test using one reply bit}

Partition the first $J$ ranks, $1\le J\le m$, into consecutive bands. In each band with first rank $r$ and length $h$, choose an integer $1\le l\le h$, $0<u\le1$ and $\pi>0$ with $2\sum\pi\le1$ over the bands. Use the incidence correlations $\gamma_j$ of Section~\ref{size}. In each band put
\[
 a=\exp(-n\pi^2\gamma_h^2 u^2/128),\qquad
 b=\exp(-n\pi^2\gamma_l^2 u^2/128),
\]\[
 e=\max\{l a,\ a+\exp(-n\pi u/32)+8h a/\pi+b\}.
\]
Let $p_*=(1-\max e)_+$ and define
\[
 A_0=\frac{1}{J+1}+\sum\frac{B u}{r},\qquad
 V_0=mA_0+\sum\left(\frac{8h/u+ma}{l}+\frac{4l}{u}+mb\right),
\]
again over bands.

\begin{prop}\label{freeupper}
Two waves suffice for $\Gain_2\ge\max\{1,m p_*^2/V_0\}$.
\end{prop}
\begin{proof}
If relying on gain one, use uniform choice. For the other guarantee assume $\eps>0$ (at $\eps=0$ the error bounds give $p_*=0$). Give each voter independently at most one wave-band label with probability $\pi$ for each of this band's two labels. Start each name at weight $A_0$. In wave one ask for incidence in the whole band. For each name add the decoded signs among assigned voters and divide by $n\pi\gamma_h$. Give weight $1/l$ to each name estimated at least $u/4$. In wave two use fresh independent signs. In each assigned voter's own order within the band take the first $l$ names whose first estimates reached $3u/4$. Fill any vacancies with distinct dummies and ask for incidence on this set. Use the same estimator with $\gamma_l$ and give weight one to each name estimated at least $u/2$. Normalize all accumulated weights by their actual sum $Z$.

\para{Expected mass}
By Hoeffding on independent decoded signs with assignment zeros the first estimate errs by at least $u/8$ in a specified direction with probability at most $a$ per name. Conditional on assignments and the first wave, the second estimate has the same bound $b$ about the assigned incidence count divided by $n\pi$. One can again include deterministic zeros up to $n$ summands. At most $8h/u$ names have frequency at least $u/8$, so the first purchase has expected size at most $8h/u+ma$. If $N_2$ voters have the second label, at most $4lN_2/(n\pi u)$ names have assigned incidence count at least $n\pi u/4$. Since $\E N_2=n\pi$, the second expected size is at most $4l/u+mb$. Hence $\E Z\le V_0$.

\para{Each prefix}
Fix a benchmark. Ignore its occurrences in this band if its frequency is below $u$. Otherwise take the fixed set of names of frequency at least $u/2$. For each benchmark occurrence with at least $l$ such names through it in the band, the first purchase pays one unit on the prefix except with probability at most $la$, by testing $l$ specified names. Let $D$ be the number of other occurrences. Ignore them if $D<nu$.

If $D\ge nu$, at least $3\pi D/4$ of those rows get the second label except with probability $\exp(-n\pi u/32)$ by binomial concentration. Any predecessor in the band outside the fixed set reaches the higher threshold with probability at most $a$. Thus at most $Dh a$ assigned rows in expectation have such a predecessor passing, even allowing dependence with assignment. By Markov at most $\pi D/8$ are contaminated except with probability $8ha/\pi$. The benchmark passes the higher threshold except with probability at most $a$. On success this leaves at least $5\pi D/8$ assigned incidences of the benchmark among the first $l$ qualifying names. The second purchase pays a full unit except for the extra probability $b$. Thus each retained row separately has probability at least $p_*$ of full prefix coverage, and fewer than $nu$ rows were ignored in this band.

\para{Normalization}
For any such coverage event $E$, Cauchy--Schwarz gives $\E[\one_E/Z]\ge\pr(E)^2/\E Z$. Thus on each retained row the expected purchases cover at least $p_*^2/V_0$ times the benchmark utility. In a band the ignored rows have benchmark sum at most $nBu/r$, paid by the corresponding part of the uniform baseline before division. We have $\E[1/Z]\ge1/V_0$. Beyond rank $J$ the remaining baseline alone puts at least one on the prefix before division. This proves the bound after comparison also with uniform choice.
\end{proof}

\para{A common scale}
For $R\to\infty$ test $T=cR$ with fixed $c>0$ in \eqref{freelower}, taking $p=2/(BT)$, $s=2$ and $q=\lfloor1/(2p)\rfloor$. The first term is at most $T/2$, the prefactor of $K^n$ is $O_c(\sqrt R)$ and $\ln K=O_c(\eps^2/k^2)$ by Taylor expansion. Hence $Y\gtrsim_c k^2\ln R$ is necessary.

Conversely use $J=\lfloor R\rfloor$, dyadic bands $r,\ldots,\min(2r-1,J)$, $l=\lceil\sqrt h\rceil$, $\pi=(1-2^{-1/8})r^{-1/8}/2$ and $u=r^{7/8}/k$. For $Y\ge C' k^2\ln R$ with sufficiently large absolute $C'$, both $a,b\le R^{-5}$ since $h\le r$ and $\gamma_j\gtrsim\eps/\sqrt j$. Also $n\pi u\gtrsim k\ln R$, so $p_*\to1$. The baseline costs $O(k)$, the count terms $O(k\sum r^{-3/8})=O(k)$ and the error terms $O(mR^{-5}\ln R)=o(k)$. This gives gain of order $R$.

\section{If a voter sends the other bit}\label{incentive}

The survey bounds evaluate prescribed responses. Protecting the ranking against an observer does not by itself constrain the gain from bypassing the prescribed randomizer. There is a simple extra safeguard if the analyst can draw a fresh coin \emph{after} a reply. We give the details because the private questions are public and a deviating voter may already know which names they favor.

\begin{prop}\label{obey}
Fix $0<\gamma\le1$. In all the one-bit constructions replace $\eps$ in the performance guarantees by
\[
 \eps'=2\,\operatorname{arctanh}\left(\frac{\gamma}{2+\gamma}
                                                \tanh(\eps/2)\right)
                      \asymp\gamma\eps .
\]
The observed raw answers still have lifetime privacy $\eps$ under prescribed play. Conditional on the history and question at a voter's only response, any bit chosen instead of the prescribed response can multiply expected utility by at most $1+\gamma$, with other voters following the protocol. This holds for nonnegative utilities including cases of zero expected utility.
\end{prop}

\begin{proof}
Have the voter send the original bit at exponent $\eps$. The analyst then independently keeps that sign with probability $(1+\gamma)/(2+\gamma)$ and negates it otherwise. Use only the resulting sign for all questions and computations from then on. Neither the raw sign nor the realized processing coin may separately affect any subsequent question, computation or prescribed response, even if visible afterwards. The conditional means of all sign channels used here are $\rho$ times functions of modulus at most one independent of $\rho$ at a fixed design. Their effective means now have $\rho$ replaced by $\tanh(\eps'/2)$. Choose the design and decoding for $\eps'$ from the start.

Fix the question and history, and even the voter's own random choices if desired. Write $x,y\ge0$ for continuation utilities conditional on the two possible processed signs. They depend on the raw reply only through that sign. The two choices of raw bit give expectations
\[
         \frac{(1+\gamma)x+y}{2+\gamma},\qquad
         \frac{x+(1+\gamma)y}{2+\gamma}.
\]
Each is at most $1+\gamma$ times the other, so the same holds against the prescribed mixture. The coin must be unknown at the time of the reply.
\end{proof}

Thus for any fixed $\gamma>0$ the orders in Theorem~\ref{order} survive. In Theorem~\ref{sharp} one can even take $\gamma\to0$ with $\ln(1/\gamma)=o(\ln Y)$ without changing the equivalent. In the growing-wave upper bound one can take $\gamma\to0$ if $Y/(k^2 M)\to\infty$, slowly enough that $\gamma^2Y/(k^2M)$ stays sufficiently large. These are guarantees relative to prescribed play. We do not claim exact truthfulness, good welfare at arbitrary equilibria or a necessary cost of the safeguard.

\section{Boundaries and checks}

The order transition separates learning a useful set from asking about its members together on individual ballots. The sharp simultaneous threshold additionally depends on the price of a preceding name at each rank. At the other end, the fixed-wave obstruction concerns a winner's own hidden sign. None of these comparisons requires recovering a profile.

Two quantitative questions stay within this model. What is the least population multiplier recovering $\kappa$ with unlimited interaction? What is the exact distortion at intermediate fixed depths and polynomial population? The exponents in our depth lower bound are sufficient for a gap. We do not assert a matching upper threshold. Bounded public communication, a trusted collector releasing only the winner, and a separate cost for sending questions would change the assumptions.

The proofs here are written arguments. The \href{https://github.com/joshnunley/private-surveys/tree/v1.0.0}{companion (v1.0.0)} checks selected finite inequalities in Lean, including the loss from averaging a deal under a stated decomposition, the real mixing extension, the block-count balance, the conditional density comparison and the final sign-flip summation. For Section~\ref{scale} it verifies the pointwise power bound for one reply history. The averaging identities for the actual balloting model, angular cancellation, concentration and the passage to transcript probabilities remain written. The real-exponent tilt and the Gaussian pilot in Section~\ref{finiteprice} are separate written arguments. The finite tests of Section~\ref{explicit} are also written proofs. The formal development does not verify the asymptotic theorems. Exact finite examples are illustrations independent of the proofs.


\begin{thebibliography}{99}
\small
\bibitem{freq} R. Bassily and A. Smith.
\href{https://arxiv.org/abs/1504.04686}{Local, private, efficient protocols for succinct histograms}. 2015.
\bibitem{implicit} C. Boutilier, I. Caragiannis, S. Haber, T. Lu, A. D. Procaccia and O. Sheffet.
\href{https://www.sciencedirect.com/science/article/pii/S0004370215000892}{Optimal social choice functions: A utilitarian view}. Artificial Intelligence, 2015.
\bibitem{heavy} M. Bun, J. Nelson and U. Stemmer.
\href{https://arxiv.org/abs/1711.04740}{Heavy hitters and the structure of local privacy}. arXiv:1711.04740.
\bibitem{reweight} B. Flanigan, A. Procaccia and S. Wang.
\href{https://procaccia.info/wp-content/uploads/2023/02/stakes.pdf}{Voters with stakes can ward off bad candidates}.
\bibitem{margins} Q. Hillebrand, P. Manurangsi, V. Suppakitpaisarn and P. Vajanopath.
\href{https://arxiv.org/abs/2608.18772v2}{Decisive margins in differentially private voting}. arXiv:2608.18772v2.
\bibitem{df} Y. Dagan and V. Feldman.
\href{https://arxiv.org/abs/1911.04014}{Interaction is necessary for distributed learning with privacy or communication constraints}. arXiv:1911.04014.
\bibitem{rounds} M. Joseph, J. Mao and A. Roth.
\href{https://arxiv.org/abs/1907.00813}{Exponential separations in local differential privacy}. arXiv:1907.00813.
\bibitem{stakes} A. Kahng and G. Kehne.
\href{https://ansonkahng.com/docs/papers/highstakesvoting.pdf}{Worst-case voting when the stakes are high}.
\bibitem{learn} S. P. Kasiviswanathan, H. K. Lee, K. Nissim, S. Raskhodnikova and A. Smith.
\href{https://arxiv.org/abs/0803.0924}{What can we learn privately?} SIAM Journal on Computing, 2011.
\bibitem{private} F. Mohsin, A. Liu, P.-Y. Chen, F. Rossi and L. Xia.
\href{https://doi.org/10.1613/JAIR.1.13734}{Learning to design fair and private voting rules}. Journal of Artificial Intelligence Research, 2022.
\bibitem{cost} J. Nunley.
\href{https://hexagonmath.org/abs/2612.05215v2}{The cost of incentives and information in utilitarian voting}. Hexagon 2612.05215v2.
\bibitem{joint} J. Nunley.
\href{https://hexagonmath.org/abs/2612.05498v2}{How much of a ballot must stay together? Welfare guarantees from counts and sampled ballots}. Hexagon 2612.05498v2.
\bibitem{trusted} J. Nunley.
When can a private winner preserve welfare? Unpublished manuscript.
\end{thebibliography}
\end{document}